\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.08in,headheight=15pt,headsep=15pt,footskip=28pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage{xcolor,microtype,fancyhdr}
\definecolor{ink}{HTML}{144D59}
\usepackage[colorlinks=true,allcolors=ink,bookmarksnumbered=true,pdfauthor={David Ganz},
pdftitle={Defining degree and universal linear sections of the unit tensor orbit closure}]{hyperref}
\pdftrailerid{}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\brk}{\underline{\mathrm R}}
\newcommand{\bcrk}{\underline{\mathrm{cR}}}
\newcommand{\PP}{\mathbb P}
\newcommand{\CC}{\mathbb C}
\newcommand{\RR}{\mathbb R}

\newcommand{\QQ}{\mathbb Q}
\newcommand{\tr}{^{\mathsf T}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv\,#1}}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\rk}{rank}

\author{David Ganz}
\begin{document}
\begin{center}
{\Large\bfseries Defining degree and universal linear sections\\[4pt]
of the unit tensor orbit closure\par}
\vspace{.65em}{\large David Ganz\par}
\end{center}
\begin{abstract}
Let $V_r$ be the variety of $r\times r\times r$ tensors of border rank at most $r$.
For $9n(n+1)+1\le r$ we construct an integer tensor of rank and border rank
$r+1$ at which every separating equation of $V_r$ has degree at least $2^n$
in one specified entry. On the same coordinate line there are exactly $2^n$
tensors of rank $r$, all real and smooth on $V_r$. A second line has intersection
length $2^n$ at a single smooth point. The results hold also for the closure of
the spans of schemes of length at most $r$ on the Segre variety.
We realize every affine scheme of finite type over an algebraically closed
field as an affine-linear section of some $V_r$, with its full ideal and
with the intersection supported in the smooth locus. Grouped powers preserve
the inverse image ideal. For a finite scheme we can assign a single tensor
entry to each parameter. The construction completes a prescribed rank-one
matrix section by isolated points and uses its finite algebra to detect
infinitesimal intersections. Direct sums give linear side length for
arithmetic circuits with gate coordinates. We also determine how field
extensions affect certain optimal decompositions. Finally we obtain
NP-hard additive gaps of every fixed size for complex border rank,
using a classification of low-rank moment matrices.
\end{abstract}
\tableofcontents

\section{The degree needed to separate one tensor}
Let $k$ be algebraically closed. Write $V_r$ for the reduced orbit closure of
$\sum_{i=1}^r e_i\otimes e_i\otimes e_i$ under $\GL_r(k)^3$. Allowing the three
matrices to be singular gives precisely sums of at most $r$ simple tensors.
Since the invertible triples are dense, $V_r$ is the affine cone over the
$r$th secant variety of the three-factor Segre in this format.
Write $C_r$ for the reduced affine cone obtained by taking the closure of
the union of spans of finite schemes of length at most $r$ on that Segre.
We have $V_r\subseteq C_r$. All defining ideals below are ideals of the
reduced ambient loci, even when their pullbacks have nilpotents.

How large a degree is required to cut out $V_r$ as a set? For an exterior
point $P$ we call $F$ a separator if $F$ vanishes on the locus and $F(P)\ne0$.
It suffices to make a single exterior point difficult to separate. We arrange
that changing one entry of $P$ in many different ways gives optimal decompositions.

\begin{theorem}\label{thm:main}
Let $r\ge19$ and put
\[
 n=\left\lfloor\frac{\sqrt{4r+5}-3}{6}\right\rfloor .
\]
Over $\CC$ there is an explicit tensor $P_r$ with entries in
$\{-1,0,1,8\}$, symmetric slices, and a coordinate $z$ such that
\[
 \mathrm R(P_r)=\brk(P_r)=\bcrk(P_r)=r+1,\qquad
 \deg_z F\ge 2^n
\]
for every separator $F$ of $P_r$ from $V_r$ or $C_r$.
The degree bound also holds on the space of symmetric slices for the
closure of sums of $r$ tensors $x\otimes x\otimes y$.
The ordinary three-factor degree bound holds over every algebraically
closed field, allowing nonsymmetric slices in characteristic two.
\end{theorem}

Here $\mathrm R,\brk,\bcrk$ denote ordinary rank, border rank and border
cactus rank. The maximum degree in any defining family is at least
$2^{\sqrt r/3-O(1)}$. Individual equations of small degree can still vanish on the locus.

\begin{theorem}\label{thm:overview}
Given $I\subseteq k[t_1,\dots,t_m]$, there are $r$ and an affine-linear
embedding $T$ in the space of cubic-format tensors such that for every
$a\ge1$ the ideals of $V_{r^a}$ and $C_{r^a}$ both pull back under
$t\mapsto T(t)^{\otimes a}$ to $I$. At every closed point of the inverse
image both target varieties are smooth and agree locally. If the quotient
algebra is finite and nonzero, $T$ may be chosen so that each parameter
changes just one entry, with different entries for different parameters.
\end{theorem}

Products group corresponding tensor factors. Theorem~\ref{thm:affine}
gives the construction for arbitrary ideals, including size control from
branching programs. Theorems~\ref{thm:smooth} and~\ref{thm:algebra} give the
last assertions. We prescribe singularities of the section without requiring
singularities of the ambient secant variety.

\subsection{Context}
Draisma and Kuttler \cite{DK} proved that for fixed border rank the
degree needed for set-theoretic equations admits a bound independent of
the number and dimensions of the factors. Our example constrains the
dependence on rank already for three equal factors. Jelisiejew, Landsberg
and Pal \cite{JLP} give equations on specified concise loci in small
dimensions. See also Jagie\l\l a and Jelisiejew \cite{JJ} on unrestrictions.
Our tensors have a full third flattening. We allow smaller support
in the other two factors, so the lower bound leaves open the corresponding
question for tensors concise in all modes.

Passing from a tensor to its slice space is central to Grassmann secants
\cite{BL}. The exact decomposition problem here asks for a basis of
rank-one matrices, a special case of the basis problem in \cite{NSU}.
For limits, graded data retain information lost by following individual
summands. Border apolarity and its cactus version provide a general
framework \cite{BB,BBc}. Our finite-section argument develops the
restricted-minor method in \cite{Ganz}. That work reduces a discrete
decision problem to a rank-one section and discusses conditional circuit
bounds. Here the section varies over a parameter scheme. A root count
yields an unconditional degree obstruction, and finite presentations
recover the scheme structure.

The distinction between secant and cactus equations is important for
determinantal tests \cite{Cactus,DM}. The point of Theorem~\ref{thm:main}
is outside both loci. Degree, monomial count and arithmetic circuit size
measure different features. Iterated squaring illustrates why the first
two bounds alone give no comparable circuit lower bound.
For the broader variety membership problem see \cite{BILPS}.

\subsection{Three questions about the same matrix section}
For the degree question the key is to count rank-one points
while changing a single entry. Sections~\ref{sec:sections}--\ref{sec:pencil}
suffice for the set-theoretic lower bound. To keep multiplicities
we study the finite algebra of this section. With that information
we can impose several equations at a cost additive in their formats
(Theorem~\ref{thm:addformats}). It gives both the circuit construction
of Theorem~\ref{thm:circuits} and lower bounds on the ordered list of
degrees in Theorem~\ref{thm:degrees}.

The second question asks over which field the missing point
exists. Sections~\ref{rrfield}--\ref{rrlocal} keep track of rational
points, real limits and auxiliary tensors returned unchanged by a
restriction. In the setting of Theorem~\ref{rrcattheorem}, the least
degree $d$ of a common field of definition controls the least rank
$2d-1$ of such an auxiliary tensor. Theorem~\ref{rrarbitrary}
gives examples for every $d\ge2$ with solutions at every completion
of the rationals.

For the last question we replace the absence of a rank-one
point by the absence of any matrix of small positive rank.
Sections~\ref{sec:gap}--\ref{sec:robust} can be read separately.
The reduction there uses rectangular tensors with a full third
flattening. Its inputs with optimal rank have many rank-one
points, whereas its negative instances avoid an entire
determinantal variety in projective space. This difference gives
an additive gap and a quantitative distance estimate.

\section{Slice spaces, limits and products}\label{sec:sections}
For a matrix subspace $W\subseteq k^p\otimes k^q$ let
$Z(W)=\PP(W)\cap(\PP^{p-1}\times\PP^{q-1})$ with the Segre embedding
and scheme-theoretic intersection. Its equations in $\PP(W)$ are the
two-rowed minors. A tensor with $r$ independent slices spanning $W$
has rank at least $r$ by flattening. It has rank exactly $r$ if and
only if $W$ admits a rank-one basis. Indeed, in a length-$r$
decomposition the matrices must span $W$, and a basis expansion gives
the converse. The third vectors in any such decomposition form a basis.

\begin{lemma}\label{lem:limit}
For such a tensor $T$ with $\bcrk(T)\le r$, every positive degree of
the coordinate ring on $W$ modulo the restricted minors has dimension at
least $r$. If $Z(W)$ is finite its scheme length is at least $r$.
\end{lemma}
\begin{proof}
First take $T$ in the span of a finite scheme $D$ of length at most
$r$ on the three-factor Segre. Pull back matrix linear forms to $D$
by projection onto the first two factors. If a form restricts to zero,
multiplication by any third-factor linear form gives a hyperplane
equation on the span. Thus the kernel of restriction is contained in
$W^\perp$. The image has dimension at least $r$ and at most the length
of $D$, since the restricted sheaf is invertible on a finite scheme.
Equality follows, with kernel $W^\perp$. Choose a matrix form nonzero
at all support points. Its restriction trivializes this sheaf.
Multiplication by its $(d-1)$st power preserves surjectivity onto
sections in degree $d$. The minors vanish under restriction, giving
the dimension bound.

For fixed $d$ this inequality is closed on the full-flattening open set.
In the $r$ slice coordinates take the coefficient matrix of all products
of a minor with a monomial of degree $d-2$. Bounding its rank above is a
closed condition (degree one is automatic). This explains why we take
the ideal before saturation. Closure gives the inequality for border
cactus rank. The Hilbert function of a finite projective scheme eventually
equals its length, since saturation changes only finitely many degrees
and the Hilbert polynomial is constant \cite[Chapters I and III]{Hart}.
\end{proof}

\begin{lemma}\label{lem:product}
If $Z(W)$ and $Z(U)$ are finite reduced schemes, the section of the
grouped product $W\otimes U$ consists of their pairwise products, all reduced.
\end{lemma}
\begin{proof}
Write a rank-one matrix in the grouped space as $x_{ik}y_{jl}$.
For fixed $k,l$ the submatrix in $i,j$ belongs to $W$. Fix a
nonzero $y_{\cdot l}$. If the $x_{\cdot k}$ span more than a line,
linear combinations give a projective line in $Z(W)$, which is
impossible. The same reasoning for $y$ splits the matrix as a product
of two rank-one matrices. Contraction in either position puts each
factor in its required space. Conversely all such products work,
and the two projective factors are recovered by nonzero contractions.

Over the dual numbers normalize at a pivot
$x_{i_0k_0}=y_{j_0l_0}=1$. In the block $k_0,l_0$ both
normalized vectors are constant by reducedness of $Z(W)$. In each
block $k,l_0$ the change of $x_{\cdot k}$ times the fixed
$y_{\cdot l_0}\tr$ belongs to $W$. Hence the change is a multiple of
$x_{\cdot k_0}$ by the same line argument. Its $i_0$ coordinate is
zero by reducedness of $Z(U)$ at $i_0,j_0$. Thus it vanishes.
Using $k_0,l$ proves the same for $y$. Every tangent space is zero,
which proves the assertion by Nakayama's lemma.
\end{proof}

\begin{theorem}\label{thm:finite}
If $Z(W)$ consists of $b<r$ reduced points, then for every $a\ge1$
\[
 \brk(T^{\otimes a})\ \ge\ \bcrk(T^{\otimes a})\ >\ r^a .
\]
The corresponding conclusion holds for a grouped product of spaces with
finite reduced sections whenever the product of their cardinalities is
smaller than the product of the slice dimensions.
\end{theorem}
\begin{proof}
Products of slice bases are independent. The section lengths multiply by
Lemma~\ref{lem:product}, so Lemma~\ref{lem:limit} gives the result.
\end{proof}

Adjoining a separate diagonal rank-one slice on a fresh row and column
adds a single reduced point to the section. In a pivot chart the zero
cross-block entries force all coordinates in the other block to vanish.
Padding the matrix dimensions by zeros has no effect on the section.

\begin{remark}[Topological limits]
Over a nondiscrete locally compact valued field the ordinary topological border-rank version of Theorem~\ref{thm:finite} needs only $b<r$ rational projective rank-one points with zero projective tangent. The product proof still works. For the one-copy assertion take a sequence of rank-at-most-$r$ tensors converging to the given tensor. Their slices are eventually independent and converge as spaces by a pivot minor. Each space has a projective rank-one basis. Compactness gives simultaneous limits. Each limit is a rational rank-one point in the limiting space. If the section is empty this is already impossible. Otherwise two of the $r$ points must meet. Normalize in a common pivot chart. Divide their difference by a largest coordinate of that difference and pass to a nonzero limit with pivot entry zero. It belongs to $W$ and kills the differentials of all minors by the quadratic difference identity. This contradicts zero tangent. Here we use the usual real, complex or non-Archimedean absolute value topologies.

\end{remark}

\section{Completing a linear section by isolated points}\label{sec:complete}
We now work over an arbitrary field. A square of a column $x$ means
$xx^{\mathsf T}$ without complex conjugation. The construction converts
a single rank-one point outside a chosen hyperplane into an entire
rank-one basis. We must control tangent directions at every added point.
\begin{theorem}\label{thm:extension}
Let $A$ be a matrix subspace, with a hyperplane $K$ having a basis of $s$ matrices of ranks at most $h$. Choose $\ell\ge3$ with $\ell^2-3\ell+2\ge h$. There is a larger matrix subspace $W$, formed by adding $3\ell$ rows and $3\ell$ columns for each basis element, such that

\begin{enumerate}
\item $W$ meets the original matrix block exactly in $A$.
\item There are $2\ell^2s$ specified independent rank-one matrices spanning a hyperplane of $W$ which meets $A$ exactly in $K$.
\item The projective rank-one section of $W$ is the disjoint union, as a scheme, of the original projective rank-one section of $A$ and those $2\ell^2s$ reduced rational points.

\end{enumerate}
The construction works over every field. In characteristic different
from two, if $A$ is symmetric then $W$ may be taken symmetric, with the
specified matrices squares. For two-sided lifts without a symmetry
requirement, the weaker condition $2(\ell-1)(\ell-2)\ge h$ suffices.
\end{theorem}

\noindent\textit{Proof of Theorem~\ref{thm:extension}.} We prove the assertions in three steps.
\subsection{A configuration with a unique dependence}

Use coordinates in three groups of $\ell$ indexed by $\mathbb Z/\ell$. Form $2\ell^2$ triples
\[
 P_{ij}=(i,j,i+j),\qquad N_{ij}=(i,j,i+j+1).
\]
Write $y_f$ for the column with a one in each selected coordinate and zeros elsewhere. Write $Y$ for the matrix of these columns and $J$ for the diagonal of signs, positive on $P$ and negative on $N$.

We have $YJY^{\mathsf T}=0$. Every pair of coordinates in different groups occurs twice with opposite signs, and each single coordinate occurs equally often with either sign. The resulting relation among the squares is unique up to scaling. Indeed coefficient cancellation at the pairs forces opposite values on adjacent triples, and the graph joining triples which agree in two places is connected. Each $P_{ij}$ is adjacent to $N_{ij},N_{i-1,j},N_{i,j-1}$. Contracting the first set of edges gives the connected square grid on the torus.

The span of these squares contains exactly their projective rank-one points. Symmetry makes each such point a square up to scalar. Within each group off-diagonal entries vanish. Differences of group sums annihilate the matrices on the left. Thus the vector has exactly one nonzero entry in each group with the same value, normalized to one.

Suppose a missing triple $(a,b,c)$ gave such a point. In the adjacency graph delete the three edges belonging to its three pairs. The remaining graph is connected. To see this, contract all surviving $P_{ij},N_{ij}$ matching edges. Only the pair at $(a,b)$ is left uncontracted. Away from this cell the deleted grid edges are in row $a$ and column $b$, one in each. All intact rows other than $a$ and columns other than $b$ together connect every other cell. Each of the two uncontracted vertices is attached to that grid because neither of the other deleted edges touches either vertex, by the missing-triple hypothesis. Connectivity again forces alternating coefficients. They give zero even at the three deleted pairs, a contradiction. This works in characteristic two as well.

In a projective matrix chart with a diagonal pivot normalized to one, the two-rowed minors and symmetry identify the matrix scheme with squares of vectors having that coordinate one. At a displayed point the within-group equations kill all first-order changes of unused coordinates. The group sums kill the rest. Thus the projective section is reduced at every displayed point.

\subsection{Lifting the relation}

Put $N=\ell^2$. The signed form with matrix $J$ is nondegenerate on $k^{2N}$. The row space $U$ of $Y$ is totally isotropic of dimension at most $3\ell-2$ by the two group-sum relations. In $U^\perp/U$ the induced form is nondegenerate of dimension at least $2h$ under the first bound, and at least $h$ under the weaker bound. Choose matrices $P,Q$ each with $h$ rows in $U^\perp$ satisfying $PJQ^{\mathsf T}=I_h$, by choosing independent classes and their duals. For a prescribed matrix $M=LR^{\mathsf T}$ of rank at most $h$, pad this factorization with zero columns and use $X=LP$, $X'=RQ$. Then
\[
 XJX'^{\mathsf T}=M,\qquad XJY^{\mathsf T}=X'JY^{\mathsf T}=0 .
\]

For symmetric data in characteristic different from two, take a symmetric rank factorization $M=LCL^{\mathsf T}$ with $C$ symmetric of size $h$ after padding. One obtains this by taking a basis of the image and applying a left inverse on both sides. We may choose $P,Q$ with both self-pairings zero. In fact the subspace $F$ of vectors equal on matched positive and negative coordinates satisfies $F^\perp=F$. The image of $F\cap U^\perp$ in $U^\perp/U$ has dimension $N-\dim U$ by the rank of the pairing of $F$ with $U$. Choose the rows of $P$ there. After choosing duals, replace $Q$ by $Q-\frac12(QJQ^{\mathsf T})P$. Set
\[
 X=X'=L(P+\tfrac12 C Q).
\]
This gives the same identities. Over the rationals these operations use linear algebra of polynomial bit size by minor bounds, with a bounded number of successive elimination stages. For fixed $h,\ell$ and a fixed finite list of integer matrices in small coordinate blocks the lifts may be chosen once over the rationals.

\subsection{Assembly and scheme structure}

For each basis element $M$ of $K$ take a separate pair of auxiliary row and column blocks. With subscripts denoting columns, form
\[
 B_f=\binom{X_f}{y_f}\binom{X'_f}{y_f}^{\mathsf T},
\]
padding all other auxiliary blocks by zero. Write $B$ for the span of all these matrices over all basis elements. Their signed sum in each block is precisely its prescribed $M$. Conversely vanishing of the auxiliary diagonal blocks forces the coefficients in each block to be proportional to the unique relation. It also kills the mixed blocks by the identities above. Independence of the $M$ proves independence of all the $B_f$ and gives $B\cap\text{(original block)}=K$. Set $W=A+B$. Its dimension is $r=2\ell^2s+1$.

A rank-one point with all auxiliary diagonal blocks zero lies entirely in the original block, since its mixed blocks also vanish. Scheme-theoretically, near a pivot in the original block write the rank-one matrix as the normalized pivot column times the normalized pivot row. The ideal generated by their auxiliary coordinates is contained in its square, because mixed entries are fixed linear combinations of auxiliary diagonal-block entries. At any point of the original section this ideal vanishes in the local ring by Nakayama's lemma. The remaining equations are exactly those of the original section.

If an auxiliary diagonal block is nonzero, the off-block zeros force all the other auxiliary coordinates to vanish. In a normalized diagonal chart that block is one of the reduced squares just classified. Both mixed blocks are uniquely determined by it. They determine the original portions of the two vectors via the pivot. This works in the local ring as well, so the point is reduced and is exactly the indicated $B_f$. This proves the theorem.

\hfill\(\square\)

\begin{remark}[Parameters]\label{rem:base}
The same proof works over a parameter ring whenever we have a split
basis of the prescribed spaces, with $A=K\oplus kH$ after replacing
$k$ by the base ring, and lift identities over that ring. Indeed
the auxiliary projection has constant image and a constant linear
splitting on that image. Its kernel in each coefficient block is the
single signed relation after arbitrary base change. Thus all mixed
entries are linear functions of the auxiliary diagonal blocks over
the base. The pivot arguments are local ring calculations and apply
unchanged, even to nonreduced bases. The added points are disjoint
sections. In particular, writing $M=LR^{\mathsf T}$ with $L$ constant
and $R$ affine-linear in the parameters keeps the two-sided lift
affine-linear. Only one of the two factors varies.
\end{remark}

\section{A pencil moving in one tensor entry}\label{sec:pencil}
\begin{theorem}\label{thm:pencil}
Suppose $n\ge1$ and $r\ge r_0=9n(n+1)+1$.
In characteristic different from two there is a pencil $T(t)$ with
symmetric slices and a single varying entry $-t$. Over the algebraic
closure it has rank $r$ precisely at the $2^n$ distinct roots of
$f^{\circ n}(t/4)$ for $f(u)=u^2-2$. At every other parameter its
rank and border cactus rank are both $r+1$. The same dichotomy holds
over the reals for ordinary rank and Euclidean border rank. For each
positive grouped power the minimum $r^a$ is attained at exactly the
same parameters, even for border cactus rank over the algebraic closure.
\end{theorem}
\subsection{Encoding an orbit of a quadratic map}
First work in characteristic different from two. Use symmetric matrices with indices $0,1,\ldots,n,*$. Write $A(t)$ for the linear space given by
\[
 \begin{aligned}
 M_{ii}&=2M_{0,i+1}+8M_{00} &&(1\le i<n),\\
 M_{nn}&=8M_{00},\\
 M_{*i}&=0 &&(0\le i\le n),\\
 M_{**}&=2M_{01}-tM_{00}.
 \end{aligned}
\]
The free coordinates are $M_{00}$ and the $s=n(n+1)/2$ off-diagonal entries in the first $n+1$ indices. The hyperplane $K$ given by $M_{00}=0$ is independent of $t$. Its coordinate basis matrices have rank at most three. Each consists of a symmetric off-diagonal pair and at most one additional diagonal entry. Let $H(t)$ have free coordinates $M_{00}=1$ and all off-diagonals zero. It varies in exactly one entry, by $-t$ there.

The projective rank-one points of $A(t)$ are easy to read. For a square $xx^{\mathsf T}$ with $x_0=0$, all $x_i^2$ and $x_*^2$ vanish. Otherwise normalize $x_0=1$. Then $x_*=0$, $2x_1=t$, and writing $u_i=x_i/2$ we have $u_1=t/4$. For $f(u)=u^2-2$ we must have
\[
 u_{i+1}=f(u_i)\quad(1\le i<n),\qquad f(u_n)=0 .
\]
Thus a point exists exactly when $f^{\circ n}(t/4)=0$. It is then unique and reduced by the same chart equations. There are $2^n$ distinct roots over the algebraic closure. Indeed $0\mapsto-2\mapsto2\mapsto2$ never returns to zero, so the derivative of the iterate cannot vanish at a root. Over the reals the roots are
\[
 8\cos\left(\frac{(2j+1)\pi}{2^{n+1}}\right),\qquad 0\le j<2^n,
\]
by the double-angle identity.

\subsection{A signed integral lift}
Apply the extension of Theorem~\ref{thm:extension} with the smaller configuration $\ell=3$ to the fixed basis of $K$. Here we use the lifting identities directly, since the general sufficient size bound in that theorem is conservative. Order the columns by the positive triples first and then the negative triples, with lexicographic order on $(i,j)$ starting at zero within each half. In the two rows of the off-diagonal pair, followed by the row for the extra diagonal if present, use the following rows for $X=X'$ and take all other rows zero.
\[
\setcounter{MaxMatrixCols}{18}\setlength{\arraycolsep}{2.3pt}\begin{pmatrix}
0&0&0&0&0&0&-1&1&0&0&0&0&-1&1&0&0&0&0\\
0&0&0&1&0&0&0&0&-1&0&0&0&1&0&0&0&0&-1\\
0&-1&0&0&1&-1&0&0&1&0&0&-1&0&0&0&0&0&1
\end{pmatrix}.
\]
Direct multiplication gives $XJY^{\mathsf T}=0$, and the signed Gram matrix of the three rows has off-diagonal entries one in positions $12,21$, diagonal entry two in position $33$, and zero elsewhere. This is exactly the required lift, with the third row omitted when unnecessary.

\subsection{The threshold}
The $18s$ auxiliary slices are fixed, independent and rank one. Take $H(t)$ as the remaining slice, padded by zero on auxiliary coordinates. The matrix size $n+2+9s$ is at most the number $r_0=18s+1$ of slices. Add $r-r_0$ rank-one slices on separate fresh diagonal coordinates, then pad the matrix dimensions by zeros to $r$. The independent slices now form the tensor $T(t)$.

The extra diagonal summands contribute just their own reduced points. In a rank-one chart with a pivot in any one block, all other vector entries are zero by the vanishing cross-block entries. Thus the complete projective rank-one section consists of $r-1$ specified points and one additional point precisely at the roots. That point has $00$ entry one and the slice coefficient of $H(t)$ is one, since it belongs to $A(t)$ and the remaining part of its expansion lies in $K$. In particular the $r$ points are independent. For clarity, the $00$ entry alone need not vanish on the auxiliary slices.

At a root, a rank-one basis gives an exact decomposition of length $r$. Away from the roots the reduced section has only $r-1$ points. The finite-section test rules out border cactus rank $r$ or less. On the other hand, for any one root $\alpha$,
\[
 T(t)=T(\alpha)-(t-\alpha)\, e_*\otimes e_*\otimes e_{r_0},
\]
numbering the original final slice by $r_0$. Thus ordinary rank, border rank, cactus rank and border cactus rank are exactly $r+1$ off the roots. This also proves the real statement. The upper bounds use equal first two factors and the lower bounds allow all factors to vary.

All auxiliary entries are in $\{-1,0,1\}$. The only additional constant needed for $H(t)$ is eight. The pencil can be constructed deterministically in time polynomial in $r$.
Theorem~\ref{thm:finite} gives the strict inequality for each power off the roots.
At a root the decomposition tensors directly and the product flattening is full.
This proves Theorem~\ref{thm:pencil}.

\begin{remark}\label{rem:orbit}
More generally replace the constant $8$ in the $i$th diagonal
equation by $-4c_i$, keeping all lifts. The conditions then read
$u_1=t/4$, $u_{i+1}=u_i^2+c_i$, $u_{n+1}=0$. Even at a repeated
root the extra point in that fixed fibre is reduced. The chart
equations successively determine every coordinate over a ring.
The multiplicity occurs in the parameter, as Corollary~\ref{cor:contact} will show.
\end{remark}

\begin{example}[Two iterations]
Take $n=2$, $s=3$ and $r=55$. The three free off-diagonal
positions are $01,02,12$. With $E_{ij}$ a matrix unit, the first
two kernel vectors are $E_{01}+E_{10}+2E_{**}$ and
$E_{02}+E_{20}+2E_{11}$, and the third is $E_{12}+E_{21}$.
The auxiliary blocks provide $54$ fixed squares. The slice that
remains is diagonal with original entries $(1,8,8,-t)$.
On setting $x_0=1$, the additional square has
$x_1=t/2$ and $x_2=t^2/8-4$. The last condition $x_2^2=8$
becomes
\[
 t^4-64t^2+512=0.
\]
All four roots are real and simple. With the two eights in the
original diagonal replaced by zeros the test becomes $t^4=0$.
In the latter case, over $k[t]/(t^4)$ the vector
$(1,t/2,t^2/8,0)$ gives the missing square explicitly. Its second
nonconstant coordinate detects the obstruction on passing to
$k[t]/(t^5)$. Corollary~\ref{cor:contact} shows that no alternative
decomposition avoids that obstruction.
\end{example}

\subsection{Characteristic two}
In characteristic two replace the recurrence by $M_{ii}=M_{0,i+1}$ for $i<n$ with $i\ge1$ and $M_{nn}=M_{01}$. Keep the starred cross terms zero and use $M_{**}=M_{01}-tM_{00}$. The condition becomes $t^{2^n}=t$, with $2^n$ distinct roots. The basis element at $01$ may now have rank four. With $\ell=3$ the nondegenerate quotient in Theorem~\ref{thm:extension} has dimension at least four, so we can choose four independent classes and their duals. Use its two-sided lift over the prime field. Take an exterior parameter in the algebraic closure. If a prime-field exterior point is wanted instead, replace $M_{nn}=M_{01}$ by $M_{nn}=M_{01}+M_{00}$. This gives $t^{2^n}=t+1$ with distinct roots and exterior point zero.

\subsection{Separators and other tests}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
In characteristic different from two take $P_r=T(0)$ without further scaling. Any separating polynomial restricts to a nonzero polynomial in $t$ vanishing at all $2^n$ roots. Since only one entry varies, its degree in that entry is at least $2^n$. In characteristic two the modified equation has the same number of distinct roots. On the partially symmetric subspace in characteristic zero the same conclusion applies to the closure using only sums with equal first two factors, since the positive instances have such decompositions.

Use the shifted equation in characteristic two. Solving
$9n(n+1)+1\le r$ for the largest integer $n$ gives the stated formula.
\end{proof}
\begin{corollary}\label{cor:cost}
For the characteristic-zero pencil of Theorem~\ref{thm:pencil}
the following constraints hold.
\begin{enumerate}
\item Some equation of any set-theoretic defining family, finite or infinite, must separate this point. This includes ideal generators. The bound concerns the maximum required degree, not the least degree of a nonzero equation.
\item A matrix test using minors of size at most $b$ and entries of degree at most $d$ cannot separate this point if $bd<2^n$ and all its test minors vanish on the locus. In particular any complete collection of such necessary tests must reach this product bound somewhere.
\item Even the restriction of a separator to the pencil needs at least $2^{n-1}+1$ monomials by Descartes' rule of signs applied to a nonzero real or imaginary part. There are $2^{n-1}$ positive roots. Since the varying entry has zero constant term, this requires that many distinct exponents of the entry in the original polynomial. High degree and many monomials do not imply large unrestricted arithmetic circuits.

\item For every fixed positive $a$, at the grouped power $P_r^{\otimes a}$ any polynomial separating from border rank at most $r^a$ has total degree at least $2^n/a$. Indeed the power pencil has degree at most $a$ and the finite-section product rule keeps the exterior point outside even the border cactus locus.
\item For each order $d\ge3$ one can tensor the pencil with fixed nonzero vectors in the remaining modes. Contraction back and extension by these vectors preserve ordinary and border rank. With standard basis vectors the variation is still in just one entry.
\item Over the reals a quantifier-free Boolean formula in signs of polynomials defining real border rank at most $r$ must have sum of degrees at least $2^n$. On the pencil ignore polynomials identically zero there. At an isolated accepted parameter at least one remaining polynomial vanishes, since otherwise all signs are locally constant.

\end{enumerate}
\end{corollary}

\section{Recovering ideals from finite sections}\label{sec:detect}

A set of parameter values cannot record how a line meets a reduced rank
locus. We recover the pullback ideal, including its nilpotents, from
the \emph{relative} scheme of rank-one points in a slice space. The
argument handles several different tensors depending on the same
parameters.

Let $k$ be algebraically closed. For a family $T$ on an affine base
$\operatorname{Spec}R$, let $T^*I(V_r)$ denote the ideal of $R$
generated by the substituted equations, and similarly for $C_r$.
Suppose the $r$ slices are independent in every closed fibre.
Their span is then a subbundle, as one sees on the open sets of invertible
flattening minors. The relative section $Z(T)$ in $\mathbb P^{r-1}_R$
is cut out by all two-rowed minors of the linear combination of the
slices with projective coefficients. Formation of $Z(T)$ commutes with
base change.

\begin{lemma}\label{lem:flatsection}
In the open set of tensors with $r$ independent slices, let $Q$ be a
closed point for which $Z(Q)$ is finite of length $r$. On a neighborhood
of $Q$, the universal section is finite. After restriction to $C_r$ it
is finite locally free of rank $r$ there.
\end{lemma}

\begin{proof}
Choose a hyperplane in coefficient space missing the finite fibre.
The projection of the intersection with that hyperplane is closed by
properness. Off this closed set the section is contained in an affine
chart, so its structural morphism is affine and proper, hence finite
\cite[Tag 02LS]{uStacks}. On a sufficiently small affine neighborhood
with ring $B$, lift a vector-space basis of the fibre algebra to $r$
generators of the finite algebra $\mathcal A$ as a $B$-module. This
uses Nakayama's lemma at $Q$ and shrinking once more. Take a presentation
\[
 B^q\xrightarrow{D}B^r\longrightarrow\mathcal A\longrightarrow 0 .
\]
At a closed point of $C_r$ in this neighborhood, the Hilbert function
bound of Section~\ref{sec:sections} forces the fibre length to be at
least $r$. Indeed the eventual value of the Hilbert function is its
length, even for a nonreduced finite projective scheme. Since there are
only $r$ generators, every entry of $D$ vanishes at that point. These
entries generate the $(r-1)$st Fitting ideal of the module
\cite[Tag 07Z6]{uStacks}. Reducedness of $C_r$ and the Nullstellensatz
place each entry in its ideal on this open set. Tensoring the presentation
with the coordinate ring of that locus now gives the assertion.
\end{proof}

\begin{proposition}[Detection of ideals under grouped products]
\label{prop:detect}
Let $R$ be a finitely generated $k$-algebra. For $1\le j\le a$ let
$T_j$ be cubic tensor families of sides $r_j$ over $R$ with independent
slices in every closed fibre. Suppose there are ideals $I_j\subseteq R$
such that
\begin{enumerate}
\item $Z(T_j)$ is the disjoint union over the base of $r_j-1$ copies of
$\operatorname{Spec}R$ and a distinguished copy of
$\operatorname{Spec}(R/I_j)$,
\item over $R/I_j$ the tensor $T_j$ is a sum of $r_j$ simple tensors.
\end{enumerate}
Put $p=\prod_j r_j$ and let $S$ be the tensor product of the $T_j$
with corresponding modes grouped together. Then
\[
 S^*I(C_p)= S^*I(V_p)= I_1+\cdots+I_a .
\]
In particular all positive grouped powers of one such family recover the
same ideal.
\end{proposition}

\begin{proof}
Write $I=\sum_j I_j$. Over $R/I$ the decompositions tensor together to
give $p$ summands. A polynomial vanishing on $V_p$ vanishes identically
after substituting a sum of $p$ simple tensors in independent variables,
because $k$ is infinite. This polynomial identity holds over every
commutative $k$-algebra. Thus
\[
 J:= S^* I(C_p)\ \subseteq\ S^* I(V_p)\ \subseteq\ I .
\]
It remains to show $I\subseteq J$, which we check locally at closed points.

The product has independent slices, by taking products of the slice
bases. By the finite-section product rule of Section~\ref{sec:sections},
at a closed parameter outside the zero set of $I$ its rank-one section
is reduced and has fewer than $p$ points. The finite-section test
(Theorem~\ref{thm:finite}) gives the unit ideal for $J$ locally.

At a closed parameter $\mathfrak m$ containing $I$, the fibre consists of
$p$ reduced points. Pass to the local base $D=(R/J)_{\mathfrak m}$.
Lemma~\ref{lem:flatsection}, applied to $S$ and pulled back along the
map into $C_p$, makes the section over $D$ finite free of rank $p$.
In its closed fibre choose the product of the distinguished points and
let $E$ be the local ring of the section at this product. The local map
$D\to E$ is flat by localization, hence faithfully flat. In particular
it is injective.

Fix $j$. Over $E$ normalize the universal rank-one matrix at an entry
which is nonzero at the selected product. Hold all row and column
indices outside position $j$ at the indices of this entry. The
resulting submatrix belongs to the span of the slices of $T_j$,
because contraction in the other positions sends a product of slices
to a scalar multiple of its $j$th slice. The pivot is a unit and all
two-rowed minors vanish. The submatrix therefore gives a morphism
$\operatorname{Spec}E\to Z(T_j)$ over the parameter space. Its closed
point maps to the distinguished point. An open subset of a local
spectrum containing the closed point is the entire spectrum, so this
morphism factors through $\operatorname{Spec}(R/I_j)$. The image of
$I_j$ in $E$, and thus in $D$, is zero. This holds for every $j$,
giving $I_{\mathfrak m}\subseteq J_{\mathfrak m}$.
\end{proof}

The proof uses a product rule only over residue fields. We have avoided
assuming that a product of sections describes the relative scheme over
an arbitrary nonreduced base.

\begin{corollary}[Contact with a coordinate line]\label{cor:contact}
For the pencil of Section~\ref{sec:pencil} in characteristic different
from two, allow constants $c_1,\ldots,c_n$ as there. Define
\[
 u_1=t/4,\qquad u_{i+1}=u_i^2+c_i\quad(1\le i\le n).
\]
At every positive grouped power $a$ the ideals pulled back from both
$V_{r^a}$ and $C_{r^a}$ are $(u_{n+1})$ in $k[t]$.
\end{corollary}

\begin{proof}
In the original block, the chart with $x_0=1$ covers the projective
section, since a geometric point with $x_0=0$ would have all coordinates
zero. The starred cross term with that pivot forces $x_*=0$. The starred
diagonal equation then gives $2x_1=t$. The other diagonal equations
eliminate the successive $x_i=2u_i$ and finally impose precisely
$u_{n+1}=0$. These substitutions take place in coordinate rings.
The auxiliary and added diagonal points are separate copies of the
base by the construction in Theorem~\ref{thm:pencil}. Over the quotient
by $(u_{n+1})$ the normalized square has coefficient one on the
distinguished slice $H(t)$ modulo the span of the other slices. Replacing
$H(t)$ by this square is an invertible shear. Expressing the old slices in
the resulting rank-one basis gives the decomposition required by
Proposition~\ref{prop:detect}.
\end{proof}

For $c_i=0$ throughout, the ideal is $(t^{2^n})$. The entire
scheme-theoretic length $2^n$ is concentrated at one point on a line
whose varying direction is a coordinate tensor. More precisely, for
each $a,b\ge1$, the power pencil is a sum of $r^a$ simple tensors over
$k[t]/(t^b)$ exactly when $b\le 2^n$. For the forward implication apply
the polynomial identities used in Proposition~\ref{prop:detect}. For
the converse reduce the decomposition over $k[t]/(t^{2^n})$.
This measures contact along the specified line, with no restriction on
other curves through the same tensor.

\section{Affine schemes as linear sections}\label{sec:affine}

For exact tensor rank, encodings of polynomial solvability appear in
Shitov~\cite{uShitov} and Schaefer and
\v{S}tefankovi\v{c}~\cite{uSchaefer}. The latter give stable equivalence
to a constrained realization space of decompositions
\cite[Corollary 3.7]{uSchaefer}. Here the coordinates being restricted
are the entries of the tensor itself. We obtain equality of ideals
inside the given parameter ring.

\begin{theorem}\label{thm:affine}
Let $I=(f_1,\ldots,f_b)\subseteq R=k[t_1,\ldots,t_m]$ over an
algebraically closed field. There is an affine-linear embedding
$T:\mathbb A^m\hookrightarrow k^{r\times r\times r}$ with
\[
 \big(T^{\otimes a}\big)^*I(V_{r^a}) =
 \big(T^{\otimes a}\big)^*I(C_{r^a}) = I
 \qquad(a\ge1)
\]
using grouped powers. The first $r-1$ slices are given as rank-one
matrices and all $r$ slices are independent everywhere. In particular
every affine scheme of finite type over $k$ occurs as a scheme-theoretic
affine-linear section of a reduced unit tensor orbit closure.

For a presentation by algebraic branching programs with affine-linear
weights, let $v$ count vertices after the linear-size normalization
specified below. One can take
\[
 r=32\left(\frac{v(v+1)}2-1\right)+1 .
\]
The construction takes polynomially many field operations. A presentation
by arithmetic circuits gives the same quadratic side-length bound in
the normalized description size if additional gate coordinates are
allowed.
\end{theorem}

\subsection{A linear space of matrices of constant dimension}

We first describe the device used to impose equations. For quadrics
$q_1,\ldots,q_b$ in $v$ variables $x$, denote by $\widehat q_j$ the
linear form on symmetric matrices obtained by replacing $x_i x_l$ by
$M_{il}$. This convention uses no division by two. Form the graph
\begin{equation}\label{eq:graphuni}
 M\ \longmapsto\ G(M)
   =\operatorname{diag}\big(M,\widehat q_1(M),\ldots,\widehat q_b(M)\big),
 \qquad M=M^{\mathsf T}.
\end{equation}
Its image has constant dimension even if the equations specialize to
dependent forms. The projective rank-one section of the image is
isomorphic over the base to the projective zero scheme of the $q_j$.
Indeed $M=0$ forces every entry to vanish. A nonzero symmetric rank-one
matrix over a field has a nonzero diagonal entry, by its two-rowed
minors. In a chart normalized by such an entry the minors identify
$M$ with $xx^{\mathsf T}$ for the pivot column $x$, and the off-block
zeros force all extra diagonal entries to vanish. These identities
over the chart ring give the inverse of the square map projectively.
They apply with coefficients in any parameter algebra.

\subsection{A branching program as a relative point}

A branching program here is an acyclic directed graph with source $0$.
The value at vertex $j$ is the sum of the products of the edge weights
along paths from $0$ to $j$. The source value is one. We use the
commutative version of the branching program model
\cite{uNisan}, with several output vertices. Join separate programs
at the source, give each output its own copy via a unit edge, and add
a vertex receiving weight $t_i$ from the source for each parameter.
Split high fan-out by binary trees of unit edges, including at the
source. In doing so, retain the weight $t_i$ on the last edge into
each added vertex. The resulting tail has value one but need not be
vertex $0$. The vertex count is at most linear in the original numbers
of edges, vertices, outputs and parameters.
Use a dummy vertex if necessary so $v\ge2$.

Index vertices in topological order. Use the $v$ coordinates $x_j$
and the list $\mathcal L$ of linear forms
\[
 L_j=x_j-\sum_{i\to j}w_{ij}(t)x_i\quad (j\ne0),\qquad
 x_j\quad(j\text{ an output}).
\]
Repeated edges in the sum are counted separately. The recurrence
equations express every $x_j$ as the program value times $x_0$.
Thus $x_0=1$ is a global projective chart and the remaining output
equations give precisely $R/I$. Replace each $L\in\mathcal L$ by
$x_iL$ for all $i$. This preserves the projective scheme, since some
$x_i$ is a unit on each standard chart.

\subsection{Lifts with bounded support}

Apply \eqref{eq:graphuni} to these quadrics. Put $H=G(E_{00})$,
and take as the kernel of the functional $M_{00}$ the graph of all
other symmetric coordinate matrices, with a one in both positions
for each off-diagonal pair. The kernel has a basis of size
$s=v(v+1)/2-1$. Each $x_j$ occurs in at most four forms in
$\mathcal L$, by the fan-out bound, the recurrence for $j$ and the
possible output equation. Consequently the coefficient of $x_i x_j$
can occur in at most eight of our indexed quadrics, using multipliers
$x_i$ or $x_j$. Every graph basis matrix is supported on at most ten
rows and the same ten columns, with these supports fixed independently
of any specialization. For a basis element $M'$ take a matrix $U$ of
these coordinate columns and write
\[
 M'=U D(t) U^{\mathsf T}=(U D(t)) U^{\mathsf T}
\]
with zeros padded to ten columns in each factor. The second factor is
constant and the first is affine-linear.

Use the two-sided construction of Theorem~\ref{thm:extension} with
$h=10$ and $\ell=4$, for which $2(\ell-1)(\ell-2)=12\ge 10$.
The $32s$ specified matrices are rank one with affine-linear
entries. Adjoin $H$ as the last slice. The original graph has side
$v+v|\mathcal L|\le 2v^2\le4s$, and the lift adds $12s$, so zero
padding gives a cube of side $r=32s+1$. The extension applies over
the parameter ring. In particular the relations among the projected
auxiliary squares have constant coefficients, and each mixed block is
a linear function over $R$ of its auxiliary block. Thus the relative
rank-one section contains exactly the $r-1$ disjoint sections and
$\operatorname{Spec}(R/I)$, including their scheme structure.

Over $R/I$ the program values with $x_0=1$ give a square in the graph.
Its difference from $H$ is a linear combination of the kernel basis,
and each such basis element is a signed sum of specified slices.
Replacing $H$ by this square is again a shear. The new slices are
outer products over $R/I$, which gives the required decomposition by
changing the third factors. Proposition~\ref{prop:detect} proves the
ideal equalities.

For the embedding assertion, consider the added vertex $j$ for $t_i$
and its incoming edge from a vertex $p$, so that $L_j=x_j-t_i x_p$.
The coefficient of $x_p^2$ in $x_pL_j$ is $-t_i$. The graph of
$E_{pp}$ is either $H$ or a fixed signed sum of specified slices.
Reading the indicated diagonal entry therefore recovers $-t_i$ by
a constant linear functional on the tensor entries. This gives a
linear left inverse to the parameter map.

Finally, dense polynomials admit programs of polynomial size by using
one path per monomial, with a separate edge for the coefficient.
For circuits over $k$ using addition, subtraction and multiplication,
introduce a coordinate for each gate and impose its defining equation,
then set the designated outputs to zero. Successive elimination of
the new coordinates identifies the quotient ring with the original
one. Each gate equation uses a bounded-size branching program, so the
same bound applies in the enlarged coordinate space. This completes
the proof of Theorem~\ref{thm:affine}.

\begin{remark}
For characteristic different from two, the symmetric construction in
Theorem~\ref{thm:extension} with $\ell=5$ and the same support matrices $U$ gives
symmetric slices of degree at most two in the parameters, now with $r=50s+1$. The vectors
in each displayed square are affine-linear. The same linear readout
and ideal identities hold, although the embedding can now be quadratic.
\end{remark}

\section{Projective feasibility in coefficient space}\label{sec:projective}

We now vary the equations of a projective scheme and ask for
the existence of a point. The final slice must be replaceable by a
rank-one matrix over the ground field regardless of which chart
contains a solution. We give two constructions, one retaining a product
with projective space and one using a coordinate flag. The latter lets
us track the multiplicity of the resultant.

\begin{theorem}\label{thm:projective}
Fix positive degrees and a number $m\ge1$ of variables. Let $F$ vary
over tuples of forms of those degrees over a field $k$, with projective
zero scheme $X_F$. There is an affine-linear embedding of the coefficient
space into cubic tensors $F\mapsto T(F)$ of side $r$ with $r$ independent
slices everywhere, the first $r-1$ supplied as rank-one matrices.
For every extension $L/k$ and $a\ge1$,
\[
 X_F(L)\ne\varnothing
 \quad\Longleftrightarrow\quad
 \operatorname{rank}_L(T(F)^{\otimes a})=r^a .
\]
Over algebraically closed $L$ the same equivalence holds for border rank,
cactus rank and border cactus rank. Over $\mathbb R$ and finite extensions
of $\mathbb Q_p$ it holds for ordinary topological border rank.

The size and construction cost are polynomial in the dense coefficient
description including the variable list. In characteristic different
from two a variant with coefficient degree at most two has symmetric
slices and admits decompositions with equal first two factors in the
positive case.
\end{theorem}

\subsection{Quadrics and two choices of auxiliary variables}

We first replace the projective equations by quadrics in coordinates
$x_1,\ldots,x_N$, preserving the scheme over the entire coefficient
space. For one variable replace each form by its coefficient times the
square of that variable, since the variable is invertible on the only
projective chart. Otherwise, let $d$ be the maximum degree and
$e=\lceil d/2\rceil$ (use $e=1$ for an empty list). Take coordinates
for all degree-$e$ monomials and impose all binomial quadrics equating
products representing the same monomial. Multiply each given form by
every monomial of complementary degree to reach $2e$, then split every
resulting monomial into two of degree $e$ in a fixed way.

The $e$th power of any monomial coordinate agrees with a product of
pure-power coordinates by repeatedly exchanging variables between pairs
of monomials. Thus the pure-power charts cover. Normalize the pivot
corresponding to $y_i^e$ to one, where the $y_i$ are the old variables.
The coordinates corresponding to $y_i^{e-1}y_j$ give the ratios
$y_j/y_i$. The exchange relations express each remaining coordinate
as the prescribed monomial in those ratios, by reducing the number of
factors different from $y_i$ one at a time. The multiple of each form
by the appropriate power of $y_i$ gives its chart equation. This proves
the assertion over the chart rings. The number of monomials needed is
polynomial in the dense input size, since $2e\le d+1$ and every
degree-$(d+1)$ monomial is a variable times a degree-$d$ monomial.
Write $Q$ for the resulting list of quadrics.

We now form either of the following projective schemes $Y$ cut out by
quadrics in a new vector $z$, together with a quadratic form $q_0$.
\begin{enumerate}
\item \emph{Product.} Take an $N$ by $N$ matrix of variables $z$,
impose its two-rowed minors, and impose $Q$ on each column.
On any pivot chart the pivot row and column recover its outer product
representation $z=xu^{\mathsf T}$. The other columns are multiples of
the pivot column. Consequently
\[
 Y\simeq X_F\times\mathbb P^{N-1},\qquad
 q_0(z)=\left(\sum_i z_{ii}\right)^2 .
\]
For a rational point $x$ one can choose $u$ to select any nonzero
coordinate of $x$, obtaining $q_0\ne0$.
\item \emph{Flag.} Take one block $z^{(j)}$ of $N$ coordinates for
each $1\le j\le N$. Put all cross-block products equal to zero. In
block $j$ impose $Q$ and multiply each of the equations
$z^{(j)}_i=0$ for $i<j$ by every coordinate in that block. On a pivot
chart all other blocks vanish and the linear equations are recovered.
Thus, scheme-theoretically,
\[
 Y\simeq\coprod_{j=1}^N
  \big(X_F\cap\{x_1=\cdots=x_{j-1}=0\}\big),\qquad
 q_0(z)=\sum_{j=1}^N (z^{(j)}_j)^2 .
\]
Use the block indexed by the first nonzero coordinate of $x$.
\end{enumerate}
In each case $Y(L)$ gives a point of $X_F(L)$, and whenever such a
point exists there is a point of $Y(L)$ with $q_0\ne0$. If there is
only one coordinate, append a dummy coordinate and kill its products
with every coordinate including itself. This preserves the projective
scheme and ensures a nonzero kernel dimension in the next step.

\subsection{Construction and decisions}

Use the quadrics defining $Y$ in \eqref{eq:graphuni}, and distinguish
the functional $\lambda(G(M))=\widehat q_0(M)$.
A diagonal unit $E$ for the first selected coordinate gives
$H=G(E)$ with $\lambda(H)=1$. From each other graph basis element
subtract its $\lambda$-value times $H$ to obtain a basis of
$\ker\lambda$. These multipliers are constants. If the graph has
matrix side $h$, use $\ell=h+3$ in Theorem~\ref{thm:extension}.
For each kernel basis element $M'$ use $M'=M'I_h$ as the two-sided
factorization. All entries of the specified rank-one matrices are
affine-linear. Alternatively in the symmetric lift use $I_h$ and
the symmetric coefficient matrix $M'$, obtaining entries of degree at
most two. Take the specified matrices followed by $H$, padding with
zeros to side $r=2\ell^2\dim(\ker\lambda)+1$. Indeed the unpadded
matrix side is $h+3\ell\dim(\ker\lambda)\le r$. The elimination steps
in the extension use only constants depending on sizes and the field.
This is polynomial time in the bit model over the rationals and over
each fixed finite field.

The relative rank-one section is the disjoint union of the specified
$r-1$ points over the base and $Y$. The tensors also retain the input
coefficients. The signed sums give the kernel basis, hence together with
$H$ recover every graph basis matrix by fixed linear operations. Their
diagonals recover the coefficients of the indexed quadrics. Restrict
to one column in the product construction or the first block in the
flag construction to read $Q$. Substituting the original monomials in
one designated multiple of each form recovers that multiple and thus
the form itself. This gives a linear readout.

Extend $\lambda$ to the slice space $W$ by zero on the span of the
specified points, which meets the graph precisely in the kernel.
A solution over $L$ supplies a rank-one matrix with $\lambda\ne0$.
It completes the specified list to a basis of $W$, yielding an exact
decomposition. Conversely, at a grouped power the flattening rank is
$r^a$. An exact decomposition of that length supplies a rank-one basis
of $W^{\otimes a}$. At least one member has nonzero value under
$\lambda^{\otimes a}$. Extend $\lambda$ arbitrarily to all matrices.
By expanding the contractions in the last $a-1$ positions in coordinate
functionals, some submatrix obtained by fixing those row and column
indices has nonzero $\lambda$-value. It lies in $W$ and has rank one,
so comes from $Y$ and gives the required solution.

In the absence of a geometric solution the section consists of the
$r-1$ reduced specified points. Theorem~\ref{thm:finite} and its product
rule exclude even the border cactus threshold at every power. In the
local-field case the absence of a rational solution leaves only the
specified rational points, all with zero projective tangent space.
The topological argument in Section~\ref{sec:sections} applies. This
proves Theorem~\ref{thm:projective}.

\subsection{Hardness with a supplied complex optimum}

The homogeneous feasibility reduction in \cite[Lemma 1]{uGKP} uses
quadratic equations from Boolean constraints. Theorem~\ref{thm:projective}
therefore gives a reduction to the threshold tests with $r-1$ specified
rank-one slices. We spell out a real variant giving additional information
with the input.

\begin{corollary}\label{cor:realuni}
For every fixed $a\ge1$ it is $\exists\mathbb R$-hard under deterministic
polynomial-time many-one reductions to test real Euclidean border rank
at most $r^a$ on grouped powers of rational families as above, even with
symmetric slices and an optimal complex decomposition over $\mathbb Q(i)$
supplied. The same reduction works for exact real rank.
\end{corollary}

\begin{proof}
Start with ETR-INV \cite[Theorem 7]{uGallery}, whose variables belong
to $[1/2,2]$ and whose equations are $x=1$, $x+y=z$ or $xy=1$.
For each variable impose
\[
 x-1/2=s^2,\quad 2-x=q^2,\quad 4-x^2=y^2
\]
with fresh auxiliaries. Homogenize every equation to degree two using
a common coordinate. At zero homogenizing coordinate the last equation
forces each $x$ and its $y$ to vanish over $\mathbb R$, and then
$s=q=0$. Thus real projective feasibility is exactly the original
test. Adjoin two more coordinates $v,w$ and the equation $v^2+w^2=0$.
This preserves real feasibility and exhibits the complex point
$v=1,w=i$ with all other coordinates zero. Use the symmetric variant
of the theorem. The indicated point gives the final square explicitly,
and the change of slice basis over $\mathbb Q(i)$ has polynomial bit
size by the minor bounds for rational linear algebra applied to real
and imaginary parts. Taking a fixed power retains polynomial size.
The flattening certifies optimality of the supplied decomposition.
\end{proof}

\subsection{Multiplicity on the resultant}

Take $m$ forms of positive degrees in $m$ variables, all coefficients
independent. Write $B$ for their affine coefficient space over an
algebraically closed field $k$, and $\rho$ for the classical resultant,
up to a nonzero scalar. We use the irreducible equation of the common
projective zero hypersurface, as in the multivariate resultant theory
of Jouanolou~\cite{uJouanolou}. Let $x_1$ in the Veronese construction
correspond to the first pure power.

\begin{corollary}\label{cor:resultant}
Use the affine-linear flag construction of Theorem~\ref{thm:projective}.
For each $a\ge1$ and either of the two reduced border loci at threshold
$r^a$, write $J_a$ for the pullback ideal on $B$ under the grouped
power. Then
\[
 \sqrt{J_a}=(\rho),\qquad
 (J_a)_{(\rho)}=(\rho)_{(\rho)} .
\]
In particular the greatest common divisor of the nonzero restricted
equations is $\rho$ up to scale. At one copy we have the stronger
equality $J_1=(\rho)$ locally at every parameter whose projective
solution scheme is contained in the first chart $x_1\ne0$.
\end{corollary}

\begin{proof}
Let $\mathcal X\subset B\times\mathbb P^{m-1}$ be the universal
incidence scheme. Evaluation at a point gives one independent linear
condition per form. Thus $\mathcal X$ is the total space of a vector
bundle over projective space, smooth and integral of dimension
$\dim B-1$. Its image is closed. Theorem~\ref{thm:projective} gives
the assertion about radicals.

There is a parameter with a single reduced solution in the first
chart. For $m\ge2$ take, for each $i=2,\ldots,m$, one form
\[
 \prod_{\nu=1}^{d_{i-1}}(y_i-b_{i\nu}y_1),
\]
where the constants for each fixed $i$ are distinct. These equations
give a reduced finite grid in $y_1\ne0$. A linear form through one
grid point and missing the others exists over the infinite field $k$.
Raise it to the remaining degree. For $m=1$ take coefficient zero.
This also shows that the image has codimension one.

On a neighborhood of this parameter, the incidence misses $x_1=0$ by
properness and hence is finite over the base. Its algebra is generated
as a module by $1$ after shrinking, by the reduced singleton fibre
and Nakayama's lemma. Thus it is a closed immersion there. Since
$\mathcal X$ is reduced, its ideal on this neighborhood is exactly
$(\rho)$. All flag components past the first disappear. Normalizing the
point by $x_1=1$ gives $q_0=1$ and hence a decomposition by a shear
over the quotient by $(\rho)$. Proposition~\ref{prop:detect} on an
affine neighborhood now gives the desired generic equality at every
power. The gcd assertion follows by unique factorization.

For the one-copy assertion let $U$ be the open set of parameters for
which the incidence misses $x_1=0$. Its projection $\pi$ over $U$ is
finite, and again only the first block occurs. Put
$\mathcal M=\pi_*\mathcal O_{\mathcal X|_U}$. Over $U$ the section
algebra is $\mathcal O_U^{\,r-1}\oplus\mathcal M$ as a module.
The following inclusion holds on $U$:
\[
 \operatorname{Fitt}_0(\mathcal M)
  =\operatorname{Fitt}_{r-1}(\mathcal O_U^{\,r-1}\oplus\mathcal M)
  \ \subseteq\ J_1\ \subseteq\ (\rho).
\]
Indeed the universal section is finite near each tensor in question,
as in Lemma~\ref{lem:flatsection}. If its algebra has a presentation
with $b\ge r$ generators, the minors of size $b-r+1$ of the relation
matrix vanish on the reduced border cactus locus by the fibre length
bound. One can add redundant generators if necessary. The Fitting
ideal commutes with base change, and the displayed equality follows
by adjoining $r-1$ free generators to a presentation of $\mathcal M$.

We verify $\operatorname{Fitt}_0(\mathcal M)=(\rho)$ at closed points
of $U$ on the image. Put $D$ equal to the regular local ring of $B$ at
such a point and let $b=\dim D$. The finite incidence algebra $M$ over
$D$ has depth $b-1$ as a $D$-module. Indeed a system of parameters of
$D/(\rho)$ restricts to a system of parameters in each local ring of
$M$ at a maximal ideal, by finiteness and dimension $b-1$. These local
rings are regular by smoothness of $\mathcal X$, so the sequence is
regular in each of them and hence on $M$. The dimension of its support
gives the opposite depth bound. Regularity of $D$ and the
Auslander--Buchsbaum formula \cite[Tags 00OC and 090U]{uStacks}
give projective dimension one. Since $M$ is torsion, it admits a
square free presentation. Its determinant generates the zeroth Fitting
ideal, has support exactly the resultant, and vanishes to order one
there by the generic calculation. Unique factorization in the
localization of the polynomial ring gives the required equality.
Off the image the module vanishes, completing the proof.
\end{proof}

This argument allows several roots and nonreduced roots in the same
chart at one copy. The assertion at general powers concerns the
divisorial part. It leaves open the presence of additional embedded
structure away from the generic point.

\subsection{A reverse reduction under a geometric promise}

One can return from the constructed class to projective feasibility
without saturating a homogeneous ideal. Work over an algebraically
closed field. Suppose $M_1,\ldots,M_r$ are independent slices with
$M_1,\ldots,M_{r-1}$ of rank one. Promise that either the tensor has
rank $r$, or its projective rank-one section consists of exactly the
$r-1$ specified reduced points. On this promise all four threshold
tests of Theorem~\ref{thm:projective} are polynomially equivalent to
projective feasibility of homogeneous quadrics, for every fixed power.
Indeed the construction there always meets the promise, and the same
answer persists at every power. We prove the reverse direction from
the original slice list.

Expand every two-rowed minor of $\sum_i z_iM_i$. No term $z_i^2$
for $i<r$ occurs. Replace the remaining monomials by variables
$y_{ij}=y_{ji}$ for $i\ne j$ and $y_{rr}$. Keep the resulting linear
equations, squaring them if desired, and impose the quadrics
\[
 y_{ij}y_{kl}=y_{ik}y_{jl}
\]
for all ordered indices, repetitions allowed, whenever all four
variables exist. The system has polynomial size. In the rank-$r$ case
a rank-one basis contains a point with $z_r\ne0$, yielding a nonzero
solution. Conversely suppose the system has a projective solution.
We rule out the negative promise in three cases.

If $y_{rr}\ne0$, scale to $y_{rr}=1$. The relations give
$y_{ij}=y_{ir}y_{jr}$ for distinct $i,j<r$, yielding a rank-one point
with $z_r=1$ and $z_i=y_{ir}$ otherwise.

If $y_{rr}=0$, draw the graph of the nonzero off-diagonal pairs.
Vertex $r$ has degree at most one by
$y_{ir}y_{jr}=y_{ij}y_{rr}$ for distinct $i,j<r$.
If a triangle exists label it $1,2,3$, and scale the whole array by
$y_{23}/(y_{12}y_{13})$ to obtain $y_{23}=y_{12}y_{13}$ in the new
coordinates. Put $z_1=1$ and $z_i=y_{1i}$ for $i\ne1$.
For $i$ outside the triangle,
$y_{2i}y_{13}=y_{1i}y_{23}$ recovers $y_{2i}=z_2 z_i$.
For distinct $i,j$ outside $\{1,2\}$ use
$y_{ij}y_{12}=y_{i1}y_{j2}$. This gives all off-diagonal entries.
The degree bound at vertex $r$ forces $z_r=0$. We again obtain an
additional rank-one point.

Finally, without a triangle there cannot be two disjoint edges,
since both alternative pairings would have nonzero products. Thus the
nonempty graph is a star, with a center $i<r$ by the degree bound
at $r$. At the known point $z=e_i$ the vector with coordinate $i$
zero and other coordinates $y_{ij}$ is a nonzero projective tangent
vector. Indeed the linear equations before squaring are precisely
the first derivatives of the minors in this direction, since only
pairs incident to $i$ contribute. This contradicts reducedness at an
isolated point. The first case alone suffices when $r=1$. The proof
explains the role of the promise: in its absence a redundant rank-one
point or an infinitesimal direction could give a solution.

\section{Smoothness at the points of intersection}
The scheme structure of a section can be prescribed even where the
ambient varieties have simple local geometry. For specific
identifiability and nonsingularity see \cite{COV}.

\begin{theorem}\label{thm:smooth}
Let $T\in k^p\otimes k^q\otimes k^r$ have independent third slices.
Suppose its rank-one section consists of exactly $r$ reduced points
with independent representatives. The border rank and border cactus
rank loci at threshold $r$ agree near $T$ and are smooth there of
dimension $r(p+q+r-2)$. The minimal decomposition is unique up to
permutation and redistribution of scalars. The conclusions persist
under grouped products, with dimensions and thresholds multiplied
mode by mode.
\end{theorem}
\begin{proof}
Lemmas~\ref{lem:limit} and~\ref{lem:flatsection} require only independence
of slices and apply in this rectangular format. Every minimal
decomposition must use the given points. Order them and normalize
each matrix at a chosen pivot. Its free entries are the pivot row and
column except their intersection. Let $D$ be the open set consisting
of $r$ independent matrices in these charts together with an invertible
matrix of slice coefficients. Taking linear combinations defines a
morphism from $D$ to the ordinary border locus. Write $d$ for our
chosen lift.

Over local Artin $k$-algebras with residue field $k$, every deformation
of $T$ in the border cactus locus lifts uniquely to a deformation of
$d$. Indeed, over such a base $E$, Lemma~\ref{lem:flatsection} gives a
finite free algebra of rank $r$ reducing to $k^r$. Its ordered primitive
idempotents lift uniquely across the nilpotent ideal. For a square-zero
step the correction to $e$ is $-(e^2-e)/(2e-1)$ since the denominator
is a unit. Uniqueness preserves orthogonality and the sum. Each summand
is projective over a local ring, hence free of rank one and generated
by its unit. Thus the section splits as $r$ labelled copies of $\Spec E$.

Normalize their matrices at the chosen pivots. They form a basis of
the lifted slice space because their basis determinant is a unit on
reduction. The slice coefficients are unique. Conversely a lift of
$d$ provides these same sections, since a section of a disjoint union
of copies of a local base is determined by its closed point. These
constructions are inverse and functorial in $E$. Applying them to
successive quotients by powers of the maximal ideals gives inverse
maps of completed local rings.

The completed local ring of the border cactus locus is a power series
ring in $r(p+q-2)+r^2$ variables. The map factors through the ordinary
border locus, so the completed ideal of the inclusion vanishes.
Faithful flatness of completion gives equality of local ideals, hence
equality on a neighborhood. Regularity gives smoothness over the
algebraically closed field. For products apply Lemma~\ref{lem:product}
and independence of products of bases.
\end{proof}

Every point of the scheme in Theorem~\ref{thm:affine} therefore maps
into this smooth open set, even after any power. The same holds at
the special parameters of Theorem~\ref{thm:pencil}. With all $c_i=0$,
the prescribed straight line lifts through order $2^n-1$ but fails at
order $2^n$. This is compatible with unobstructed abstract deformations.
Every ambient coefficient of the line is fixed. The order of a freely
chosen degeneration approximating a given tensor \cite{LL} is a
different invariant.

\section{One coordinate for each parameter of a finite scheme}
For finite schemes the dimension of the coordinate algebra controls
a particularly sparse construction. For multiplication tensors in
degeneration theory see \cite{BLa}. Here the algebra supplies the
matrix space before completion. It need not be smoothable.

\begin{theorem}\label{thm:algebra}
Let $B=k[t_1,\ldots,t_m]/I$ have finite dimension $d\ge1$ over $k$.
There is an embedding as in Theorem~\ref{thm:overview} in which each
$t_i$ occurs only as $-t_i$ in one entry of the distinguished slice.
These entries are distinct diagonal positions. One may take
$r=O(d(d+m))$, and in characteristic different from two all slices
may be symmetric.
\end{theorem}
\begin{proof}
Choose a basis $b_0=1,b_1,\ldots,b_{d-1}$ of $B$. Denote the residue
of $t_i$ by $\beta_i$. For $\lambda\in B^\vee$ form the block matrix
\[
 A_t(\lambda)=\operatorname{diag}\left(
  (\lambda(b_jb_l))_{0\le j,l<d},
  \big(\lambda(\beta_i)-t_i\lambda(1)\big)_{1\le i\le m}\right)
\]
with scalar blocks in the second list. The first row determines
$\lambda$. Only the functional dual to $1$ in the dual basis
contributes the parameters.

At a geometric point of the projective rank-one section the first row
is nonzero, so by symmetry the $00$ entry is nonzero. Use the single
chart $\lambda(1)=1$ on the relative section. The minors at this pivot
give exactly
\[
 \lambda(b_jb_l)=\lambda(b_j)\lambda(b_l),\qquad
 \lambda(\beta_i)=t_i.
\]
Conversely these relations give a square with zero appended coordinates.
Over every base algebra they say that $\lambda$ is a unital algebra
map with prescribed generator values. The relative section is therefore
$\Spec B$ over parameter space with its full scheme structure. At a
fixed closed parameter the fibre is empty or one reduced point even
when $B$ has nilpotents.

Enlarge the span by one fixed identity matrix on a separate block
of side two. This adds no rank-one points since its block has rank
two whenever nonzero. At the original pivot its coefficient vanishes
scheme-theoretically by the minors. The constant hyperplane
$\lambda(1)=0$ now has dimension $d$, including this new direction.
Apply Theorem~\ref{thm:extension} with $h=d+m+2$ and
$\ell=\lceil\sqrt h\rceil+2$. The count $r=1+2\ell^2d$ dominates
the matrix side $h+3\ell d$ since $2\ell^2-3\ell\ge h$. Pad with
zero rows and columns.

All auxiliary matrices are constant. Over $B$ the universal character
gives a square with distinguished coefficient one. Replacing the
distinguished slice by it is an invertible shear.
Proposition~\ref{prop:detect} proves the ideal identities and
Theorem~\ref{thm:smooth} applies at every point of the intersection.
The stated size estimate follows.
\end{proof}

\begin{example}
For a monic polynomial $g$ of degree $d\ge1$ take $B=k[z]/(g)$ with
its power basis. The first block is a Hankel matrix whose entries are
moments $\lambda(z^j)$ reduced by the recurrence $g$. One scalar
block prescribes $\lambda(z)=t$ in the normalized chart. Both
pulled-back ideals are $(g(t))$ at every power. Thus any nonempty
finite list of points with prescribed positive multiplicities occurs
on a coordinate line. For iterated quadratics the construction of
Section~\ref{sec:pencil} uses only quadratic size in the number of
iterations even though the algebra here has exponential dimension.
\end{example}

\section{Several equations at the same rank threshold}\label{sec:blocks}

The product in Proposition~\ref{prop:detect} imposes simultaneous
equations at a cost multiplicative in the side lengths. We now show
that one can pay their sum. The point is to understand a direct sum
on the locus where all its third slices are independent. We do not
need a formula for the rank of a direct sum at arbitrary thresholds.

\subsection{A rule for adding formats}

Use a common affine base $\Spec R$ as in
Proposition~\ref{prop:detect}. Suppose $T_i$, $1\le i\le b$, have
sides $r_i$ and satisfy its two hypotheses, with ideals $I_i$.
Assume also that the slices in each factor are independent in every
closed fibre. Form
\[
 B=T_1\oplus\cdots\oplus T_b,\qquad
 r=\sum_i r_i,\qquad I=\sum_i I_i .
\]
The three index sets are partitioned separately into the indicated
blocks, with entries zero unless all three indices belong to the
same block.

\begin{theorem}[Addition of formats]\label{thm:addformats}
For $a\ge1$ put $B_a=B^{\otimes a}$ with corresponding modes grouped.
Then
\[
 B_a^* I(C_{r^a})=B_a^* I(V_{r^a})=I .
\]
At every common closed zero the image is smooth on both loci and
has a unique minimal decomposition up to the usual equivalences.
For any commutative $R$-algebra $D$, the tensor $B_a$ over $D$
admits an expression with $r^a$ simple terms if and only if the
image of $I$ in $D$ is zero.
\end{theorem}
\begin{proof}
The rank-one section of a direct sum of matrix spaces is the
disjoint union of their sections, relatively over the base. Indeed,
localize at a pivot in block $i$. Every entry of another block
multiplied by this pivot is a two-rowed minor, since both
cross entries vanish. Hence on this chart the other blocks vanish
scheme-theoretically. The charts for different blocks have empty
pairwise intersections, and all the charts together cover.

Write $J=B_a^*I(C_{r^a})$. Direct sums and then products of the
given decompositions over $R/I$ give
\[
 J\subseteq B_a^* I(V_{r^a})\subseteq I
\]
by the polynomial identity argument of
Proposition~\ref{prop:detect}. In any closed fibre let $e$ be
the number of indices for which the distinguished point is absent.
The section of $B$ consists of $r-e$ reduced points. Its power has
$(r-e)^a$ reduced points by Lemma~\ref{lem:product}, with the empty
case following by contraction at a nonzero entry. Slice independence
is preserved. If $e>0$, Theorem~\ref{thm:finite} implies that $J$
is the unit ideal locally. If $e=0$, the given decompositions
and slice independence force the $r_i$ points in each factor to
span. Theorem~\ref{thm:smooth} gives both smoothness and uniqueness.

At a common zero $\mathfrak m$ work over $(R/J)_{\mathfrak m}$.
For each $i$, choose the point of the power section which repeats
the distinguished point of block $i$ in every position. Its local
ring is faithfully flat over this base by
Lemma~\ref{lem:flatsection}. The pivot contraction used in
Proposition~\ref{prop:detect} now produces a rank-one point of
$B$ over that ring. The direct sum chart calculation forces this
point into block $i$. Its closed point belongs to the distinguished
component, so the morphism factors through $\Spec(R/I_i)$.
Faithful flatness kills $I_i$ on the local base. Doing this for
each $i$ proves $I\subseteq J$. Finally, a decomposition over $D$
annihilates the pulled-back equations of $V_{r^a}$ by the same
polynomial identity. The converse follows by base change of the
explicit decomposition over $R/I$.
\end{proof}

The proof permits repetitions of an equation, redundant generators,
and blocks with no distinguished point anywhere. It works for a
nonreduced base. For example the last assertion tests any finite
collection of infinitesimal conditions at once. Testing only on
fields would lose this information.

\begin{corollary}\label{cor:powergraph}
In characteristic different from two there is a symmetric-slice
family $P_n(x,y)$ of side $9n(n+1)+1$, with $x,y$ varying in two
separate entries, which tests the equation $x^{2^n}=y$ in the
sense of Theorem~\ref{thm:addformats}. At every field point off
this graph its rank, border rank and border cactus rank are all
one above the side length, taking the border loci geometrically.
\end{corollary}
\begin{proof}
In Remark~\ref{rem:orbit} take $t=4x$, $c_i=0$ for $i<n$ and
$c_n=-y$. The only two varying entries of the last slice are
$-4x$ and $4y$. The eliminations of
Corollary~\ref{cor:contact} give the distinguished component
$\Spec k[x,y]/(x^{2^n}-y)$ with coefficient one on this last
slice. The fixed auxiliary points are unchanged. The same shear
gives the decomposition over the graph. At a field point off the
graph change $y$ to $x^{2^n}$ and correct the single entry by
one term. The lower bound follows from the section count.
\end{proof}

For a direct sum of these families at a field point with $e>0$
failed tests, this argument gives lower bound $r+1$ and upper
bound $r+e$. Our ideal calculation needs only the lower bound.
The graph interpretation also distinguishes two kinds of derivative.
At $x=y=0$ the tangent equation is $dy=0$, whereas setting $y=0$
first leaves a contact of length $2^n$. The two operations of
restricting to the line and discarding nilpotents give different
answers.

\subsection{One multiplication over an arbitrary field}

The power graph gives multiplication by polarization when two
is invertible. There is a second construction that works without
division and keeps all varying data in a single slice. The price
is to retain two uniquely determined squares as coordinates.

\begin{lemma}\label{lem:multgate}
For the base with coordinates $x,y,z,u,v$ the ideal
\[
 (z-xy,\ u-x^2,\ v-y^2)
\]
has a family of side $37$ satisfying the hypotheses of
Theorem~\ref{thm:addformats} over any algebraically closed field.
The first $36$ slices are fixed rank-one matrices. In characteristic
different from two all slices can be symmetric.
\end{lemma}
\begin{proof}
Take a nonzero constant $\eta$, equal to two when available and
one in characteristic two. Start with a symmetric five by five
block on $0,1,2,*,\#$ of the form
\[
 \begin{pmatrix}
 w&p&q&0&0\\
 p&uw&zw&0&0\\
 q&zw&vw&0&0\\
 0&0&0&\eta(p-xw)&0\\
 0&0&0&0&\eta(q-yw)
 \end{pmatrix}.
\]
The free coordinates are $w,p,q$. A rank-one point over a field
with $w=0$ would have $p=q=0$ by the principal two-rowed minors.
Thus the $w=1$ chart covers the section. Its equations say that
every entry away from the first row and column is the product
of the corresponding first-column and first-row entries. They
are exactly
\[
 p=x,\quad q=y,\quad u=p^2,\quad v=q^2,\quad z=pq .
\]
In particular elimination is valid over rings with nilpotents.

The hyperplane $w=0$ has two fixed basis matrices of rank three.
For $\eta=2$ use the signed three-row lift of
Section~\ref{sec:pencil} for each, putting the third row in
the appropriate starred position. In characteristic two use the
two-sided construction of Theorem~\ref{thm:extension} with $\ell=3$,
since $2(\ell-1)(\ell-2)=4$. The $36$ auxiliary points have
independent representatives spanning the lifted hyperplane.
Use these representatives and the original block $w=1,p=q=0$
as the slices. The matrix size $5+18$ fits inside $37$ and we
pad by zeros. The section assertion is relative here. The lift
uses a fixed hyperplane and the proof on pivot charts in
Theorem~\ref{thm:extension} leaves just the indicated equations
in the original block. Equivalently the auxiliary sections are
fixed disjoint sections with reduced isolated fibres, hence
locally just the base by Nakayama's lemma applied to their split
augmentation ideals. In the original chart the extra square has
coefficient one on the last slice. Shearing as before gives a
decomposition modulo the three equations.
\end{proof}

\begin{theorem}[Linear side length with gate coordinates]\label{thm:circuits}
Suppose an affine scheme in $m$ coordinates is presented by the
simultaneous vanishing of $b$ outputs of a division-free arithmetic
circuit having $g$ multiplication gates. Affine-linear operations
are free in this count. After adjoining uniquely determined
coordinates, the scheme is isomorphic to an affine-linear section
of $V_r$ and of $C_r$, where one may take
\[
 r=37(g+b+m+1).
\]
The assertion holds with the same parameter ideal at all grouped
powers, and the intersections lie in the smooth loci. The first
two factors can be taken symmetric in the sense of symmetric
matrix slices if the characteristic differs from two.
\end{theorem}

\begin{proof}
Topologically order the multiplication gates. Record a variable
$z_i$ for each gate value. Its two inputs $L_i,M_i$ are affine
forms in the original variables and earlier $z_j$, obtained by
following linear operations back to the last multiplication or
input. Apply Lemma~\ref{lem:multgate} with
\[
 (x,y,z,u,v)=(L_i,M_i,z_i,u_i,v_i).
\]
For each output affine form $F$ take a block with
$(x,y,z,u,v)=(0,0,F,0,0)$. This imposes just $F=0$. To guarantee
an embedding even in the presence of unused inputs, take one
block $(t_i,0,0,w_i,0)$ per original input. Finally include the
all-zero tuple once. The last block avoids exceptions for empty
presentations. The input variables occur individually with a
nonzero coefficient on the first starred diagonal of their
recording blocks. Each of $z_i,u_i,v_i,w_i$ can likewise be read
off in a specified entry. These linear readouts give a left
inverse of the affine map on the full parameter space.

All the hypotheses survive these affine substitutions. Direct
sum and Theorem~\ref{thm:addformats} identify the inverse image
ideal. Eliminating $u_i,v_i,w_i$ and then the gate values by
successive substitution identifies the quotient with the
original coordinate algebra. The substitutions use monic linear
equations in the variable being eliminated, hence give an
isomorphism for arbitrary affine schemes. This proves the
assertions, including the smoothness of the ambient loci along
the intersection.
\end{proof}

In this theorem the side length measures format, and the count
of multiplications measures algebraic complexity. If linear
subcircuits build large constants by repeated doubling, the bit
cost of writing their coefficients must also be counted. A
version retaining every addition gate uses the output block for
each linear relation and keeps the input coefficient sizes under
control. One can add a recording block for every retained
variable without changing the linear order of growth.

In characteristic different from two there is an alternative
with fewer auxiliary parameters. The two power graphs
\[
 P_1(L+M,q),\qquad P_1(L-M,q-4z)
\]
test the same multiplication with a single additional coordinate
$q$. Subtract the two defining equations to get $4(z-LM)=0$
up to sign. Eliminating $q$ is exact. This costs $38$ in side
length per gate and is useful when the dimension of the
parameter space is more important than the last unit of format.
For an affine constraint $F=0$ one graph $P_1(0,F)$ suffices.
The construction of Theorem~\ref{thm:affine} remains useful when
one requires a single distinguished slice for a whole system or
wants to avoid introducing gate coordinates.

\section{Degree profiles and several directions of contact}\label{sec:profiles}

A single point outside a variety tests the largest separating
degree. A finite section with independent directions can test
several degrees at once. To distinguish set-theoretic from
scheme-theoretic questions we use two sections with the same
length and different supports.

\subsection{A grid in independent coordinates}

Assume the field is algebraically closed of characteristic different
from two. Let $n_1\ge\cdots\ge n_b\ge1$, put $d_i=2^{n_i}$, and
choose
\[
 r\ \ge\ \sum_{i=1}^b (9n_i(n_i+1)+1).
\]
Make the direct sum of the pencils of Theorem~\ref{thm:pencil}
in distinct variables $t_i$, increasing the first side length to
use any surplus. Write $L(t)$ for the resulting affine embedding.
It changes exactly $b$ entries and the corresponding index
triples are disjoint in every mode. Let $g_i$ be the monic
multiple of $f^{\circ n_i}(t_i/4)$, where $f(u)=u^2-2$.
Theorem~\ref{thm:addformats} gives
\[
 (L^{\otimes a})^* I(V_{r^a})=
 (L^{\otimes a})^* I(C_{r^a})=(g_1,\ldots,g_b).
\]
In characteristic zero the entire grid is real in the chosen
rational model. We use algebraic closedness in the next
theorem, since a sum of squares can replace simultaneous real
equations for real zeros.

\begin{theorem}[How many equations must be large]\label{thm:degrees}
Let $\mathcal F$ be a finite family cutting out $V_{r^a}$ or
$C_{r^a}$ set-theoretically. For $1\le j\le b$, at least $j$
distinct members have total degree at least
$\lceil d_j/a\rceil$. More precisely, each of these $j$ members,
after substitution of $L(t)^{\otimes a}$, has degree at least
$d_i$ in some variable $t_i$ with $i\le j$. The same conclusion
holds if the common zeros on this parameter space alone are
required to be exactly the grid.
\end{theorem}
\begin{proof}
Fix grid values for $t_{j+1},\ldots,t_b$. A polynomial of
individual degree less than $d_i$ in each remaining coordinate
which vanishes on the remaining grid is identically zero.
For $j=1$ this is the root bound. For the inductive step fix
the first $j-1$ variables at grid values and apply the root
bound in the last variable. Each coefficient vanishes on
the smaller grid, so induction applies.

At least $j$ restricted equations must be nonzero. Indeed,
localize the polynomial ring in the $j$ variables at any grid
point. By the Nullstellensatz the equations generate an ideal
primary to the maximal ideal there. The local ring has
dimension $j$, so an ideal of definition requires at least $j$
generators \cite[Proposition 10.60.9]{gridStacks}. Apply the
interpolation observation to each nonzero restriction. The
degree conclusion follows since every entry of the grouped
power has total degree at most $a$ in these parameters.
\end{proof}

The conclusion is simultaneous in $j$. If the degrees of a
defining family are listed in decreasing order $D_1,D_2,\ldots$,
then $D_j\ge\lceil d_j/a\rceil$ for $j\le b$. For $a=1$ this
lower bound on the degree list of equations on the parameter
space is attained by the $g_i$ themselves. This last observation
does not assert that each $g_i$ lifts to an ambient equation
of the same degree. Generation of a pullback ideal allows
polynomial coefficients in an expression for $g_i$.

\begin{example}
For $n_1=3,n_2=2,n_3=1$ the formats are $109,55,19$, of sum
$183$. The grid has $64$ points. An equation on the parameter
space of degree seven can vanish on the grid without vanishing
everywhere, but becomes zero after fixing the last two parameters
at grid values. Equations of degree at most three vanishing on
the grid all vanish identically on the plane obtained by fixing
the last parameter at a grid value. The required list starts
at least at $8,4,2$. The argument uses only three coordinate
directions of the ambient tensor.
\end{example}

There is a stronger conclusion for generators of the ideal.
For a grid point $\alpha$, put $H_F(t)=F(L(t)^{\otimes a})$.
If $\mathcal F$ generates the ambient vanishing ideal, the
differentials $dH_F(\alpha)$ span all $b$ cotangent directions.
Indeed, differentiate the ideal identities expressing $g_i$
as combinations of the $H_F$. The derivatives of their
coefficients multiply functions vanishing at $\alpha$, and
$g_i'(\alpha_i)$ is nonzero. Select an invertible minor of
size $b$ and a nonzero permutation term in its determinant.
This pairs \emph{distinct} $F_i$ with coordinates $i$ so that
\[
 \partial_{t_i} H_{F_i}(\alpha)\ne0.
\]
With all other variables set to their values at $\alpha$, the
resulting univariate polynomial must vanish at $d_i$ points
and is nonzero. Thus one gets an assignment of the degree
requirements to individual axes at every point. For set-theoretic
families these first derivatives could all vanish.

\subsection{An intersection supported at one point}

Set every $c_i$ of the individual recurrences to zero. Denote
the new family by $L_0(t)$. At every grouped power its inverse
image ring for either locus is
\[
 A=k[t_1,\ldots,t_b]/(t_1^{d_1},\ldots,t_b^{d_b}).
\]
The support is a single smooth point of the ambient variety,
even though the intersection has embedding dimension $b$.
The next statements describe exactly what can be recovered
from jets of explicit decompositions.

\begin{proposition}\label{prop:gridjets}
Let $\mathfrak n$ denote the maximal ideal of $A$.
\begin{enumerate}
\item The length of $A$ is $\prod_i d_i$. The generating function
for $\dim_k\mathfrak n^j/\mathfrak n^{j+1}$ is
$\prod_i(1+z+\cdots+z^{d_i-1})$. Its socle is one-dimensional
and its Loewy length, meaning the least $q$ with
$\mathfrak n^q=0$, is $1+\sum_i(d_i-1)$.
\item For $D=k[\epsilon]/(\epsilon^h)$ and $t_i\in(\epsilon)$,
write $v_i$ for the first exponent in $t_i$, with $v_i=h$
for zero. There is a decomposition with $r^a$ terms over $D$
if and only if $d_i v_i\ge h$ for every $i$.
\item The reduced parameter variety of such jets is an affine
space of dimension
$\sum_i(h-\lceil h/d_i\rceil)$. Its dimensions as $h$ varies
determine the multiset of integers $d_i$.
\end{enumerate}
\end{proposition}
\begin{proof}
Monomials with exponents strictly below all the respective
bounds form a basis. Filter them by total degree. Multiplication
by $t_i$ kills just the span of those whose $i$th exponent is
$d_i-1$. Intersecting these kernels leaves the top monomial.
This proves the first assertion. Theorem~\ref{thm:addformats}
over $D$ reduces the second to $t_i^{d_i}=0$. The leading
coefficient of a nonzero $t_i$ has nonzero $d_i$th power, so
the order test follows without a condition on binomial
coefficients.

The order test sets precisely the coefficients below
$\lceil h/d_i\rceil$ to zero on field points. Hence, after
reduction, the jet conditions give the indicated linear space.
If its dimension is $J(h)$, then
\[
 J(h+1)-J(h)=b-\#\{i:d_i\mid h\}.
\]
Since every $d_i\ge2$, the difference at $h=1$ gives $b$.
For successive $h\ge2$ subtract the known counts for proper
divisors of $h$ from the divisibility count. What remains is
the multiplicity of $h$ itself.
\end{proof}

A one-dimensional test can miss much of this structure. Along
a line $t_i=\lambda_i t$ with some nonzero coefficient, the
length seen is $\min_{\lambda_i\ne0}d_i$. If all $d_i=d$,
each line through the point in this space has length $d$,
whereas the length of the full intersection is $d^b$.
Even the largest order visible on a line is smaller than the
Loewy length when $b>1$ and the degrees are equal.

\subsection{Forcing high order on a smooth curve}

There is another way to package these powers. Use $b$ graph
blocks of Corollary~\ref{cor:powergraph}, imposing
\[
 x_{i+1}=x_i^{d_i}\quad (1\le i<b),\qquad 0=x_b^{d_b}.
\]
All parameter occurrences are affine-linear. The last equation
cuts the smooth curve defined by the preceding ones in a
scheme of length $\prod_i d_i$. Elimination gives
$k[x_1]/(x_1^{\prod_i d_i})$. In particular taking all $n_i=1$
gives length $2^b$ in side length $19b$, with a curvilinear
inverse image at a smooth point. For comparison the coordinate
line of Section~\ref{sec:pencil} pays a quadratic cost in $b$
for that length. The curve here has degree growing with $b$,
so the smaller side length does not improve the lower bound
on the ambient defining degree by the line argument.

There is a direct lifting description. Start a jet with
$x_1=\epsilon$. The graph equations determine every later
coordinate uniquely as $\epsilon^{d_1\cdots d_{i-1}}$.
It survives through $k[\epsilon]/(\epsilon^{\prod_i d_i})$
and fails at the next order. In fact changing higher terms
of $x_1$ cannot cure this failure if the first coefficient
is nonzero. Its power of order $\prod_i d_i$ still has a
nonzero leading coefficient. Thus the obstruction concerns
all curves through the chosen tangent direction inside this
parameter space, with no restriction on the decomposition
other than its length.

The two sections isolate different contributions to multiplicity.
Independent equations give a large space of first-order
deformations. Successive power equations give just one such
direction, but it lifts to high order. Both statements concern
the inverse image of a reduced locus, with all its scheme
structure retained.

\section{Consequences for modules of equations}
The moving entry also constrains how degrees are distributed among
the three index sets. In degree $D$ consider an irreducible
$\GL_r(\CC)^3$-submodule of the equations, written
\[
 S_\lambda((\CC^r)^*)\otimes S_\mu((\CC^r)^*)\otimes
 S_\nu((\CC^r)^*),\qquad |\lambda|=|\mu|=|\nu|=D .
\]
Here $S_\lambda$ denotes the Schur functor.
\begin{proposition}
If a member separates $P_r$ from $V_r$, then
$\min(\lambda_1,\mu_1,\nu_1)\ge 2^n$. For a module separating
$P_r^{\otimes a}$ at the power threshold the corresponding bound on
each first row in that format is $\lceil 2^n/(a r^{a-1})\rceil$.
\end{proposition}
\begin{proof}
In the semistandard tableau description of torus weights
\cite[Lecture~6]{FH}, a symbol occurs at most once per column,
hence at most $\lambda_1$ times for the first index set. Each
monomial of a weight vector has the prescribed index counts.
Every member therefore has degree in the distinguished entry bounded
above by each first row. Apply Theorem~\ref{thm:main}.

In a power, an entry can contribute at most one factor of $t$
for each position whose first index is the distinguished first
index. For one position there are $r^{a-1}$ possible grouped first
indices with this property. Substitution into a weight vector gives
$t$-degree at most $a r^{a-1}\lambda_1$, and the same bound holds
for a sum of weight vectors. Repeat for the other modes and use
the $2^n$ roots.
\end{proof}

Can a coordinate line yield $2^{\Omega(r)}$ distinct optimal
parameters in the same cubic format? Can one force a superpolynomial
degree while keeping all three flattenings full at the exterior
point? The first asks for a more economical representation of the
recurrence. The second must address the unused directions introduced
by completion. Neither follows from large intersection multiplicity alone.

\section{Changing the field of an optimal decomposition}\label{rrfield}

A point on a linear section can give a basis after extension of the
ground field. How much of that extension is needed to obtain a
decomposition over the original field? There are several possible
meanings of this question. We begin with exact rank at the flattening
bound and examine every positive tensor power. We then allow the
decomposition to use an auxiliary tensor, provided that exactly the
same tensor is returned. The minimum auxiliary dimensions will recover
the minimum degree of a field of definition. A subsequent construction
gives integral examples for which this degree can be prescribed
arbitrarily, even though every completion of the ground field admits
a decomposition without any auxiliary tensor.

In this part the field $k$ need not be algebraically closed.
A square means $xx^{\mathsf T}$ over the indicated field. Real border
rank uses real Euclidean closure throughout. We continue to group
corresponding factors before taking ranks. If $W$ is a space of
symmetric $q\times q$ matrices over $k$, put
\[
 Z_W=\{[x]\in\mathbb P^{q-1}:xx^{\mathsf T}\in W\}.
\]
The defining equations are the quadrics induced by $W^\perp$.
The square embedding identifies $Z_W$ with $Z(W)$ from
Section~\ref{sec:sections}, including its scheme structure.
Indeed the diagonal pivot charts cover the rank-one section, and
the normalized pivot column gives the inverse in these charts.
In particular no square root of a pivot scalar is needed over $k$.

\subsection{The section of a product, including infinitesimal points}

For symmetric spaces Lemma~\ref{lem:product} admits a useful
strengthening. The absence of a finiteness assumption is important
when the rational points on a section do not give a good description
of its geometric points.

\begin{proposition}\label{rrproduct}
Let $W_j\subseteq\operatorname{Mat}_{q_j\times q_j}(k)$ be spaces of
symmetric matrices, $1\le j\le b$. The ordinary Segre map on the
vectors induces an isomorphism of schemes
\[
 \prod_{j=1}^b Z_{W_j}\ \longrightarrow\
 Z_{\bigotimes_{j=1}^b W_j}.
\]
In particular the description commutes with arbitrary extension of
the field. No assumption of irreducibility, smoothness or reducedness
is required.
\end{proposition}

\begin{proof}
Use words $\alpha=(\alpha_1,\ldots,\alpha_b)$ as grouped indices.
Write $\alpha[j:i]$ for substitution of the letter $i$ in position
$j$. The entries of every matrix in the product space are unchanged
by swapping the row and column letters in one position. Work on a
chart with $z_o=1$, where $o$ is a fixed word and $zz^{\mathsf T}$
belongs to the product space. Swapping letters in the entry
$(\alpha,o)$ gives identities in the chart ring
\[
 z_\alpha=z_{\alpha[j:o_j]}\,z_{o[j:\alpha_j]} .
\]
Set $x^{(j)}_i=z_{o[j:i]}$. Successively resetting the letters of
$\alpha$ proves $z_\alpha=\prod_j x^{(j)}_{\alpha_j}$. Fixing both
indices to $o$ outside position $j$ in the square gives the matrix
$x^{(j)}(x^{(j)})^{\mathsf T}$. This contraction of the product space
belongs to $W_j$ after base change. Conversely any tuple of such
normalized vectors supplies $z$ by the displayed product and satisfies
all the required equations. These are inverse polynomial formulas
between the two charts. They invert the same Segre morphism for every
$o$, so they agree on overlaps.
\end{proof}

For example, if all the schemes are finite, their lengths multiply
even when they have nilpotents. Over a field containing all their
support points, the local length at a tuple is the product of its
local lengths. This follows by tensoring the local finite algebras,
whose tensor product has nilpotent maximal ideal with residue field
the ground field. Likewise the projective tangent dimension at a
rational tuple is the sum of the tangent dimensions. One can see
this directly by taking the preceding charts over dual numbers.

For an extension $L/k$, let $B_L(W)$ be the $L$-linear span of the
rank-one matrices in $W_L=W\otimes_k L$, allowing the zero subspace.
We have
\begin{equation}\label{rrspan}
 B_L\left(\bigotimes_j W_j\right)=\bigotimes_j B_L(W_j).
\end{equation}
Indeed a rational point of the product is a tuple of rational points,
and taking spans of the products gives exactly the right side.
Thus if $T_j$ has a basis of $W_j$ as its $r_j>0$ slices, then
\[
 \mathrm R_L\left(\bigotimes_j T_j\right)=\prod_j r_j
 \quad\Longleftrightarrow\quad
 \mathrm R_L(T_j)=r_j\quad\text{for every }j .
\]
This criterion concerns equality with the product of the flattening
bounds. Away from that threshold rank need not be multiplicative,
as examples in the study of stochastic entanglement transformations
illustrate \cite{rrChen}. If $B_L(W)$ has dimension $b_0<r$, the
exact dimension of the span still missing at power $a$ is
$r^a-b_0^a$.

\subsection{Keeping a chosen affine chart}

We record explicitly a variant of the projective construction suited
to questions over many fields at once. Let $X$ be the affine scheme
cut out by a finite system of polynomials over a characteristic-zero
field $k$. Suppose first that they are quadratic or linear. Homogenize
to degree two with a variable $t$, and denote the forms by $Q_j$ in
coordinates $t,x_1,\ldots,x_n$. Introduce a new variable $u$, replace
each original occurrence of a constant unit in the homogenization by
$u$ in place of $t$, and add $ut-t^2=0$. In other words the forms are
\[
 ut-t^2,\qquad Q_j(u,x_1,\ldots,x_n).
\]
The chart $t=1$ is precisely $X$ with the extra coordinate $u=1$.
We keep this chart even if the projective scheme has many points at
infinity. In contrast to the construction in
Theorem~\ref{thm:projective}, here a point at infinity must never
suffice to supply the final slice.

Use the graph $G$ of \eqref{eq:graphuni} and take
$\lambda(G(M))=M_{tt}$. The slice $H=G(E_{tt})$ has rank two, since
the only additional nonzero diagonal entry is $-1$. Complete the
hyperplane $\ker\lambda$ by Theorem~\ref{thm:extension}, using the
symmetric lift. Denote the resulting space by $W$, the span of the
specified rank-one matrices by $B$, and extend $\lambda$ by zero on
$B$. The extension is well defined because $B$ meets the original
block precisely in the prescribed kernel. The value of $\lambda$
on a general member of $W$ must be computed using this extension.
The entry $tt$ alone can be nonzero on an added rank-one matrix.

Let $T$ have these $r-1$ specified matrices followed by $H$ as its
slices, with $r=\dim W$. We may take a cube by increasing the
configuration size and padding the matrix side with zeros as in
Section~\ref{sec:projective}. In this notation let
\[
 U(W,\lambda)=
 \{[z]\in Z_W:\lambda(zz^{\mathsf T})\ne0\}.
\]
By the disjoint union in Theorem~\ref{thm:extension}, all the added
points are removed on this open set. On the original graph the
condition is $t^2\ne0$. The same pivot-chart calculation as for
\eqref{eq:graphuni} therefore gives
\begin{equation}\label{rrchart}
 U(W,\lambda)\simeq X .
\end{equation}
This is an isomorphism of schemes over $k$. The use of the
hyperplane absorbs every square at infinity in an already spanned
space. In fact, for any extension $L/k$,
\[
 B_L(W)=
 \begin{cases}
 W_L&\text{if }X(L)\ne\varnothing,\\
 B\otimes_k L&\text{otherwise}.
 \end{cases}
\]
The first equality uses a single extra matrix outside the hyperplane.

\begin{theorem}\label{rraffine}
Given a finite system of rational polynomial equations presented by
arithmetic circuits, one can construct in polynomial bit time an integer
tensor $T$ with $r$ independent symmetric slices. Its first $r-1$ slices
are rank one and its last slice has rank two. Simultaneously over all
characteristic-zero fields $L$ and all $a\ge1$,
\[
 \mathrm R_L(T^{\otimes a})=r^a
 \quad\Longleftrightarrow\quad X(L)\ne\varnothing .
\]
At one copy the alternative rank is exactly $r+1$. In either case
the minimum length is unchanged if each summand must have equal first
two vectors at one copy. The open section in \eqref{rrchart} realizes
the original scheme without an extra factor.
\end{theorem}

\begin{proof}
Introduce one variable per circuit gate and a defining equation for
it. Elimination in a topological order identifies the coordinate ring
with the original one. The equations have degree at most two. Apply
the construction just given over $\mathbb Q$ and use \eqref{rrspan}.
The upper bound $r+1$ at one copy follows by splitting $H$ into two
diagonal units with scalars. All the other matrices are symmetric
rank one, hence equal to squares times scalars in their own field.
The scalar may be put in the third vector. The construction involves
polynomially many coordinates and only rational linear algebra of
polynomial bit cost, by Theorem~\ref{thm:extension}. Clear denominators
by a common nonzero integer. This preserves the section, the specified
rank conditions and the chart after transporting the functional, and
the bit length of the common product is at most the sum of the lengths
of the individual denominators.
\end{proof}

The distinction between this theorem and a border-rank statement is
essential. For instance a positive-dimensional scheme at infinity
may have many tangent directions. Applying the exact basis argument
to a limit of decompositions would need an additional hypothesis.
We supply such a hypothesis in the real construction below.

\begin{corollary}\label{rrrational}
Over $\mathbb Q$ the threshold equality in Theorem~\ref{rraffine}
is polynomial-time many-one equivalent to solvability of rational
polynomial systems, even if an optimal decomposition over
$\mathbb Q(\sqrt{2})$ is supplied. This holds also for a prescribed
fixed positive power.
\end{corollary}
\begin{proof}
Reduce first to explicit quadratic equations $f_j(x)=0$ by the gate
construction. Introduce new coordinates $b,y$ and encode a disjunction by the equations
\[
 b^2=b,\qquad b f_j(x)=0\ \text{for all }j,\qquad y^2=2(1-b).
\]
Over $\mathbb Q$ only $b=1$ is possible, and over the indicated
quadratic extension $b=0,x=0,y=\sqrt 2$ always works. Turn the cubic
equations into quadratic ones once more, introducing only bounded
degree products of the displayed coordinates. In this order of
construction the witness and every intermediate value on that branch
have polynomial bit length, even when the original circuit could
evaluate to very large integers. Apply Theorem~\ref{rraffine}.
The square at the specified point completes the given hyperplane
basis. Solving for the slice coefficients over the fixed quadratic
field supplies the decomposition in polynomial time. Tensor it for
fixed powers. In the reverse direction, write the coefficient
equations for a decomposition. If the input convention also requires
validation of the supplied decomposition and the flattening rank,
both can be checked by arithmetic over the fixed field before
outputting the equations.
\end{proof}
This is an equivalence of decision problems. It does not presume a
solution to Hilbert's tenth problem over $\mathbb Q$.

\section{One extra summand over the reals}\label{rrrealsec}

We refine Corollary~\ref{cor:realuni} in three directions. We give
the exact value of both real ranks on either side at one copy, keep
track of the topology of the real section at every power, and include
a membership argument for the decision problem. The last point can be
subtle because a definition of border rank by approximation starts
with a universal quantifier over positive tolerances.

\subsection{Closing off the points at infinity}

Write $F_j(a)=0$ for rational equations of degree at most two in
$k_0$ real coordinates. Suppose the solution set $X(\mathbb R)$ is
contained in the closed ball of squared radius $D$, where $D$ is a
known nonnegative rational number. Write $F_j^h(a,b)$ for their
homogenizations to degree two. Introduce $t,h,q$ and use the system
\begin{equation}\label{rrbound}
 \begin{aligned}
 F_j^h(a,b)&=0\quad(\text{all }j),& b^2&=bt,\\
 h^2&=bt-t^2,&
 \sum_{\nu=1}^{k_0}a_\nu^2+q^2+bt&=(D+2)b^2 .
 \end{aligned}
\end{equation}
At $t=0$ a real solution has $b=h=0$, so all the remaining coordinates
vanish by the sum of squares. On the chart $t=1$ the choice $b=0$
is impossible over $\mathbb R$. The other choice gives
\[
 b=1,\qquad h=0,\qquad
 q=\pm\sqrt{D+1-\|a\|^2},\qquad a\in X(\mathbb R).
\]
Thus the real projective zero set is the disjoint union of two
semialgebraic copies of $X(\mathbb R)$. In particular the two
sheets cannot meet. The same equations always have a point over
$\mathbb Q(i)$, given by $t=1$, $b=q=0$, $a=0$, $h=i$.
Only the equation involving $h$ has a pure $t^2$ term. This explains
the inclusion of $bt$ in the equation defining $q$. Introducing a
second pure $t^2$ there would increase the rank of the last slice.

Use the symmetric graph and hyperplane completion from
\eqref{rrchart}, now directly on \eqref{rrbound} with the functional
given on the original graph by the $tt$ entry. No new $u$ is
necessary. Again the slices consist of $r-1$ independent rank-one
matrices and a rank-two matrix. The following argument uses
reducedness only at the added points. Indeed the equation $h^2=0$
on the branch $b=t=1$ can introduce nilpotents.

\begin{lemma}\label{rrcollision}
Suppose that a real tensor has $R$ independent slices and that the
projective rank-one section of their span has fewer than $R$ real
points, each with zero projective Zariski tangent space. Then its
real Euclidean border rank exceeds $R$.
\end{lemma}

\begin{proof}
Otherwise approximate by real tensors each expressed with $R$
terms. Independence of the slices is open, so eventually the $R$
matrix factors of the terms are independent and form a basis of the
approximating slice space. Those spaces converge in the Grassmannian,
for example by expressing them in the chart of an invertible
flattening minor. Pass to a subsequence along which all $R$ projective
matrices converge. Each limit lies in the required section and at
least two must coincide. Normalize the corresponding two sequences
to have the same fixed entry equal to one, using a nonzero entry at
the limit. Divide their difference by its Euclidean norm and pass to
a further subsequence with unit limit $v$. This vector belongs to the
limiting slice space and has zero in the normalizing entry.
For each two-by-two minor $f$, subtract its values on the two
sequences and divide by the same norm. The difference quotient tends
to $df(v)$ evaluated at the common limit, by continuity of the
derivative on the joining segments. It is zero. Consequently $v$
is a nonzero tangent vector on the normalized chart of the
intersection, which is impossible.
\end{proof}

\begin{theorem}\label{rrreal}
For the integer tensor obtained from \eqref{rrbound} by clearing
denominators, the following assertions hold.
\begin{enumerate}
\item At every positive power $a_0$ the complex rank is $r^{a_0}$,
with a decomposition over $\mathbb Q(i)$. The exact real rank and
real Euclidean border rank are both $r^{a_0}$ when $X(\mathbb R)$
is nonempty. Both exceed $r^{a_0}$ otherwise. At one copy both
values in the latter case are $r+1$.
\item Let $P_X(z)$ denote the ordinary rational Betti polynomial of
$X(\mathbb R)$, taken as zero for the empty set. The Betti polynomial
of the real projective rank-one section at power $a_0$ is
\[
 (r-1+2P_X(z))^{a_0}.
\]
Its real rank-one matrices span a vector space of dimension
$(r-1)^{a_0}$ in the empty case and $r^{a_0}$ otherwise.
\end{enumerate}
\end{theorem}

\begin{proof}
Any projective solution supplies the missing square, since its
$t$ coordinate is nonzero for each of the witnesses just described.
This gives optimal decompositions by the flattening bound and
tensoring. If there is no real solution, the only real points at
one copy are the specified $r-1$ reduced isolated points of the
extension. At power $a_0$, Proposition~\ref{rrproduct} gives exactly
$(r-1)^{a_0}$ such points with zero tangent spaces. Apply
Lemma~\ref{rrcollision}. The rank-two final slice gives the matching
upper bound at one copy. The disjoint union description at one copy
and the product homeomorphism at each power give the second assertion
by additivity on finite disjoint unions and the K\"unneth formula
over a field. The real sets are compact semialgebraic sets, so the
Betti polynomials are finite. The dimensions follow from
\eqref{rrspan}.
\end{proof}

For example the equations $\sum_{j=1}^{m+1}a_j^2=1$ for $m\ge1$
give the polynomial $(r+1+2z^m)^{a_0}$. The points of the original
sphere can all be used to complete the same list of rational
summands, by either choice of the sign. The two extra components at
one copy therefore have a direct interpretation in decompositions
with the hyperplane basis held fixed. One should distinguish this
section from the space of all decompositions in which that basis
is allowed to vary.

\subsection{Deciding the two ranks}

\begin{proposition}\label{rrmember}
For explicitly presented rational tensors, testing real Euclidean
border rank at most $R$ belongs to $\exists\mathbb R$. This holds
also if the first two vectors in each term have to be equal in the
approximations.
\end{proposition}

\begin{proof}
The unrestricted threshold can be capped at the number of tensor
entries by the coordinate decomposition. For the constrained problem
first check symmetry in the two modes, a closed condition. Diagonal
matrix units and the squares of $e_i+e_j$ for $i<j$ form a basis of
symmetric matrices, yielding a polynomial cap in this case too.
Write $f(x)$ for the vector of entrywise residuals between the tensor
and the sum of $R$ terms parameterized by $x$. Its coordinates are
polynomials of degree at most three. In the product of parameter and
residual space use the two semialgebraic sets
\[
 G_f=\{(x,y): y=f(x)\},\qquad L_0=\{(x,0)\}.
\]
Their distance is exactly $\inf_x\|f(x)\|$, by orthogonal projection
onto $L_0$. The sets need not be bounded and the infimum need not be
attained.

Take $L$ a common upper bound on their description complexities in
the convention of \cite[Corollary 3.8]{rrSS}, at least five times
the ambient dimension. The explicitly expanded cubic equations after
clearing rational denominators give such a bound polynomial in the
input length. By that corollary a positive distance is at least
$2^{-2^{L+5}}$. Hence zero distance is equivalent to the existence
of real parameters and $v_0,\ldots,v_{L+6}$ satisfying
\[
 2v_0=1,\qquad v_{j+1}=v_j^2\quad(0\le j<L+6),\qquad
 \sum_\nu f_\nu(x)^2<v_{L+6}^2.
\]
This is an existential formula of polynomial length. In particular,
no a priori bound on the magnitudes of the vectors in an approximating
decomposition has entered the argument.
\end{proof}

\begin{corollary}\label{rrcomplete}
For each fixed $a_0\ge1$, the real rank and the real Euclidean
border rank tests at $r^{a_0}$ are $\exists\mathbb R$-complete
even for the grouped powers in Theorem~\ref{rrreal} supplied with
the complex decomposition. This remains true for the corresponding
tests with equal first two vectors. At one copy the reductions
separate the two consecutive values $r$ and $r+1$.
\end{corollary}

\begin{proof}
Use ETR-INV as in Corollary~\ref{cor:realuni}. For each original
variable $x$ impose $x-1/2=s^2$, $2-x=w^2$. Every resulting
coordinate has absolute value at most two. With $k_0$ coordinates
take $D=4k_0$ in \eqref{rrbound}. The rational equations and the
witness at $h=i$ have polynomial description length. Constructing the
tensor and the supplied decomposition has polynomial bit cost as in
Corollary~\ref{cor:realuni}. The positive decompositions use squares,
and the upper bound in the negative case at one copy also uses
squares. The unrestricted lower bounds therefore suffice for both
tests. Membership follows from Proposition~\ref{rrmember} and the
ordinary existential equations for exact rank, since expansion of
a fixed power has polynomial cost. The asserted hardness uses only
instances satisfying the indicated input promises.
\end{proof}

The calculation places both tests in the same complexity class as
the general real rank problem discussed in \cite{uSchaefer,rrSCM}.
The lower bound on negative instances is strict for each finite
power. We next see how it can coexist with equality of the
asymptotic ranks.

\section{Recovering fields from auxiliary tensors}\label{rrcat}

For three-tensors over $k$, write $S\to T$ when three linear maps,
one in each mode, take $S$ to $T$. Thus with
$\Delta_r=\sum_{j=1}^r e_j\otimes e_j\otimes e_j$ the assertion
$\Delta_r\to T$ means $\mathrm R_k(T)\le r$.
A catalyst for a restriction is a nonzero tensor $C$ for which
\[
 S\otimes C\longrightarrow T\otimes C.
\]
Its three support dimensions are its flattening ranks. They are
the dimensions of the smallest mode spaces needed to write it,
since a projection onto each flattening image fixes the tensor.
We always measure dimensions on these supports. Passing between the
support and any larger ambient space changes no restriction test,
by precomposing with inclusions and postcomposing with projections.

The return of the same tensor allows repeated conversions. One first
acts on a single input together with $C$, carrying through the other
inputs by identity maps. The output $C$ is then available for the
next input. Permutations grouping corresponding factors are themselves
invertible local maps. Consequently a catalyst working on several
conversions separately works on their product, and one working on a
product works on every power of that product. The converse from one
product to the separate conversions requires proof. Our argument
will give that converse at the level of the least support sizes.

For background on catalytic transformations and restrictions with
extra factors see \cite{rrChen,rrPartial,rrSteffan}. We consider a
specific equality case in which the third support dimensions of
source and target already agree. This equality forces a constraint
on the lowest matrix ranks inside the catalyst. It is the starting
point for the field extraction below.

\subsection{A common degree for a list of sections}

Fix a characteristic-zero field $k$. Let $W_j$ be nonzero symmetric
matrix spaces with ordered bases defining tensors $T_j$, and set
$r_j=\dim W_j$. Give each a nonzero functional $\lambda_j$ with
kernel spanned by rank-one matrices over $k$. Write
$U_j=U(W_j,\lambda_j)$ as in \eqref{rrchart}. Define
\begin{equation}\label{rrdegree}
 d=\min\{[F:k]: F/k\text{ finite},\ U_j(F)\ne\varnothing
                         \text{ for every }j\}.
\end{equation}
Use $d=\infty$ for the empty set of degrees. Equivalently $d$ is
the least degree of a closed point on $\prod_j U_j$. Indeed a point
over a finite extension factors through a point with finite residue
field contained in that extension, and any closed point is defined
over its finite residue field by the field form of the
Nullstellensatz. In particular this minimum need not be a greatest
common divisor of degrees.

\begin{theorem}\label{rrcattheorem}
For any list as above and positive integers $a_j$, consider
\begin{equation}\label{rrmixed}
 \Delta_N\otimes C\longrightarrow
 \left(\bigotimes_j T_j^{\otimes a_j}\right)\otimes C,\qquad
 N=\prod_j r_j^{a_j}.
\end{equation}
There exists a catalyst if and only if $d<\infty$. In that case
each of the three support dimensions of any catalyst is at least
$d$. All three minima are attained simultaneously by one tensor
working for all the individual restrictions $\Delta_{r_j}\to T_j$
and all the products. Moreover, if $s$ is the least nonzero matrix
rank in the third slice space of any working $C$, then $s$ is a
sum of degrees of finite extensions over each of which all $U_j$
have points.
\end{theorem}

The last assertion is useful when a congruence obstruction survives
after several different extensions have become available. The proof
also gives more information in the case of equality.

\begin{lemma}\label{rrlift}
Let $F/k$ be a finite extension of degree $d_0$. Write
$M_F\in F\otimes_k F^*\otimes_k F^*$ for the tensor of multiplication
of $F$ as a $k$-algebra. It has three support dimensions $d_0$. For
tensors $S,T$ over $k$,
\[
 S_F\to T_F\quad\Longrightarrow\quad
 S\otimes M_F\to T\otimes M_F \quad\text{over }k.
\]
\end{lemma}

\begin{proof}
Multiplication has full image since $1\cdot y=y$, and each input
acts faithfully by the same observation. Write $L_a$ for
multiplication by $a$ and $L_a^*$ for its dual. Evaluating on
$x,y\in F$ proves
\[
 (L_a\otimes L_b^*\otimes L_c^*)M_F
       =(L_{abc}\otimes 1\otimes 1)M_F
\]
because $a((bx)(cy))=(abc)(xy)$. In the three matrices giving the
restriction over $F$ replace entries by the operators $L_a,L_b^*,L_c^*$
in their respective modes. At each output index, summing the identity
with the input coefficients gives multiplication in the first mode
by the corresponding output coefficient. The latter belongs to $k$
and hence acts by a scalar. These are precisely the coefficients of
$T\otimes M_F$.
\end{proof}

In the situation of Theorem~\ref{rrcattheorem} a point of $U_j(F)$
completes the rank-one hyperplane basis over $F$. Thus the lemma
proves the simultaneous upper bounds. To prove necessity we first
give two linear algebra observations. The first does not assume
symmetry.

\begin{lemma}\label{rrminimum}
Let $V$ have dimension $n$ and be the span of $n$ independent
matrix slices of $T$. Suppose
$\Delta_n\otimes C\to T\otimes C$. Let $P$ be the third slice
space of $C$, of dimension $c$, and let $P_0$ be the span of its
matrices of least nonzero rank $s$. For every nonzero
$\mu\in V^*$ there exists a matrix $Y\in V\otimes P_0$ of rank $s$
such that $(\mu\otimes 1)Y\ne0$.
\end{lemma}

\begin{proof}
Act by the first two restriction maps on the source slice space
$\bigoplus_{i=1}^n E_{ii}\otimes P$. The third map forms linear
combinations, so the image contains $V\otimes P$. Both spaces have
dimension $nc$. Thus the first two maps induce an isomorphism of
the source slice space onto $V\otimes P$. Consider a generator
$E_{ii}\otimes p$ with $\mathrm{rank}(p)=s$. Its image is nonzero
and has rank at most $s$ by left and right multiplication. All its
blocks belong to $P$ and hence each nonzero block has rank exactly
$s$. There must be such a block, so the whole image has rank $s$.
It belongs to $V\otimes P_0$, as is also seen by applying the
quotient map $P\to P/P_0$ to the blocks. These generators span a
subspace of dimension $n\dim P_0$, equal to the dimension of the
latter target. Their images therefore span the entire target.
Since $(\mu\otimes 1)(V\otimes P_0)=P_0\ne0$, at least one of the
images has the required property.
\end{proof}

\begin{lemma}\label{rrcompress}
Suppose a nonzero matrix $Y$ of rank $s$ is arranged in blocks
$Y_{\alpha\beta}\in P\subseteq\operatorname{Mat}_{p\times q}(k)$
whose row and column labels run over the same finite set. Suppose
each nonzero element of $P$ has rank at least $s$ and
$Y_{\alpha\beta}=Y_{\beta\alpha}$. Then there is a label $o$ and
a factorization
\[
 Y_{\alpha\beta}=A L_\alpha L_\beta B,\qquad
 L_o=I_s,\qquad L_\alpha L_\beta=L_\beta L_\alpha ,
\]
where $A:k^s\to k^p$ is injective and $B:k^q\to k^s$ is surjective.
There is a single linear compression $\pi:P\to\operatorname{Mat}_s(k)$
with $\pi(Y_{\alpha\beta})=L_\alpha L_\beta$. Every nonzero linear
combination of the blocks compresses to an invertible matrix.
\end{lemma}

\begin{proof}
If all diagonal blocks vanish, any nonzero off-diagonal block and
its equal counterpart give a two-by-two block submatrix of rank at
least $2s$. Hence some $Y_{oo}$ has rank $s$. Factor the entire
matrix through $k^s$, writing $Y_{\alpha\beta}=A_\alpha B_\beta$.
Then $A=A_o$ and $B=B_o$ have full column and row rank respectively.
Choose $A'$ and $B'$ with $A'A=BB'=I_s$. The identity
$A_\alpha B=AB_\alpha$ gives
\[
 A_\alpha=A(B_\alpha B'),\quad
 B_\alpha=(A'A_\alpha)B,\quad
 B_\alpha B'=A'A_\alpha=:L_\alpha.
\]
The asserted compression is $p_0\mapsto A'p_0B'$. Applying it to
block symmetry proves commutation. On the span of the blocks it
preserves rank because each member has the form $A L B$.
A nonzero member lies in $P$ and has rank at least $s$, proving
invertibility after compression.
\end{proof}

The symmetry here is in the labels of whole blocks. It places no
symmetry condition on the catalyst matrices, which may even be
rectangular.

\subsection{Many positions and a bounded matrix algebra}

\begin{proof}[Proof of the lower bounds in Theorem~\ref{rrcattheorem}]
Let the support dimensions of $C$ be $p,q,c$, with $P,P_0,s$ as
in Lemma~\ref{rrminimum}. Repeat \eqref{rrmixed} with the same $C$
for $A_0\ge s^2$ groups, each group containing the original list
with the indicated multiplicities. Use $\nu$ for an individual
position and $j(\nu)$ for its type. The target slice space before
tensoring with $P$ is
\[
 V=\bigotimes_\nu W_{j(\nu)},\qquad
 \mu=\bigotimes_\nu\lambda_{j(\nu)}\in V^* .
\]
Apply Lemma~\ref{rrminimum}. The resulting rank-$s$ matrix $Y$ has
blocks indexed by words $\alpha,\beta$, and is invariant under the
exchange of row and column letters at each individual position.
It satisfies Lemma~\ref{rrcompress}. Denote the compression image
of all $P$ by $P'$ and the pivot word by $o$.

For each position let $X^{(\nu)}_i=L_{o[\nu:i]}$.
The compressed entry at $(\alpha,o)$, by a single exchange, gives
\[
 L_\alpha=L_{\alpha[\nu:o_\nu]} X^{(\nu)}_{\alpha_\nu},
 \qquad
 L_\alpha=\prod_\nu X^{(\nu)}_{\alpha_\nu}.
\]
All factors commute and $X^{(\nu)}_{o_\nu}=I_s$. Fixing the two
indices to $o$ outside $\nu$ shows that
$(X^{(\nu)}_i X^{(\nu)}_l)_{il}$ satisfies the linear equations
of $W_{j(\nu)}$ with matrix coefficients. Here each equation simply
means the prescribed linear combination of blocks vanishes. Extend
each $\lambda_j$ to a linear functional on the ambient matrix space.
Applying $\mu$ and compressing, the product formula gives
\begin{equation}\label{rrunits}
 \pi\big((\mu\otimes 1)Y\big)=
 \prod_\nu \lambda_{j(\nu)}
        \big((X^{(\nu)}_i X^{(\nu)}_l)_{il}\big).
\end{equation}
The left side is invertible by the choice of $Y$ and
Lemma~\ref{rrcompress}. Hence every factor on the right is
invertible. The expressions do not depend on the extensions of
the functionals because all the linear equations hold.
This step allows the chosen open charts to differ from coordinate
charts at the pivot.

Let $V_g$ be the span of products choosing one letter in every
position of the first $g$ groups, with pivot letters elsewhere.
These are compressed blocks $(\alpha,o)$, so
\[
 k I_s=V_0\subseteq V_1\subseteq\cdots\subseteq V_{A_0}
 \subseteq P'\subseteq\operatorname{Mat}_s(k).
\]
The inclusions follow by choosing the pivot letters in new groups.
Since $A_0\ge s^2$, some $V_{g-1}=V_g$. Multiplication on the right
by any $X^{(\nu)}_i$ in group $g$ takes $V_{g-1}$ into $V_g$, by
using pivots for all the other letters of this group. The space
$V_{g-1}$ therefore contains the entire unital commutative algebra
$E$ generated by these matrices at the positions of group $g$.
In particular $\dim_k E\le\dim P'\le c$. Each factor of
\eqref{rrunits} in group $g$ is a unit of $E$, since the inverse
of an invertible matrix is a polynomial in it by Cayley--Hamilton.

Choose a composition series of the $E$-module $k^s$. Each simple
quotient is generated by one nonzero vector and is $E/\mathfrak m$
for a maximal ideal $\mathfrak m$. This is a field $F$ finite
over $k$. Reducing the matrices of group $g$ modulo $\mathfrak m$
gives, at each position, coordinates with pivot one, satisfying
the equations of the square section and with nonvanishing functional.
Every type occurs in this group, so all $U_j$ have points over
this same $F$. In particular $c\ge\dim E\ge [F:k]\ge d$.
Adding the dimensions of the simple quotients expresses $s$ as
the asserted sum of degrees. Finally $p,q\ge s\ge d$ because $P$
contains a rank-$s$ matrix. Together with Lemma~\ref{rrlift} this
proves the theorem.
\end{proof}

Two features of the argument will be useful again. We required
a basis condition on each hyperplane only for the upper bound.
Also the number $A_0$ is chosen after fixing the putative catalyst.
No uniform bound on the size of a catalyst was assumed. The algebra
obtained by stopping at equality of successive spaces need not be
reduced. Passing to simple quotients retains divisibility information
without requiring simultaneous diagonalization.

\subsection{Rigidity at minimum third support}

Write $J_m=\sum_{i=1}^m e_i\otimes e_i\otimes 1$ of format
$m\times m\times1$. Equivalence in what follows is by invertible
changes of basis on the three supports, without permuting them.

\begin{theorem}\label{rrrigid}
Suppose $d<\infty$ in \eqref{rrdegree}. The working catalysts
in \eqref{rrmixed} whose third support dimension is $d$ are
precisely the tensors equivalent to
\[
 M_F\otimes J_m,\qquad m\ge1,
\]
where $F$ is a degree-$d$ extension admitting all the points in
\eqref{rrdegree}. Their first two support dimensions are both
$md$. The field is determined up to $k$-isomorphism by the tensor.
In particular the equivalence classes minimizing all three
dimensions are in bijection with the isomorphism classes of the
least-degree solution fields.
\end{theorem}

\begin{proof}
Take the matrix $Y$ and the algebra $E$ in the proof of
Theorem~\ref{rrcattheorem}. All inequalities
\[
 d\le [E/\mathfrak m:k]\le\dim E\le\dim P'\le\dim P=d
\]
are equalities. Thus $E$ is itself a field $F$ and the compression
identifies $P$ with $F$ as vector spaces. More precisely $E$ is
contained in a span of compressed blocks of this single $Y$.
Therefore the uncompressed blocks span all of $P$. By
Lemma~\ref{rrcompress} all of $P$ has image in $\mathrm{im}(A)$
and kills $\ker B$. On supports this forces $p=q=s$. Indeed the
first support is the sum of the column spaces of the slices, and
the second is the sum of their row spaces. The pivot block already
has both these dimensions equal to $s$. Consequently compression
is an invertible change of bases in the first two modes.

The inclusion $F=E\subseteq\operatorname{Mat}_s(k)$ turns $k^s$
into a vector space of dimension $m=s/d$ over $F$. Choosing an
$F$-basis identifies each matrix in $E$ with $m$ identical copies
of its regular multiplication matrix, and changing the slice basis
identifies the tensor with $M_F\otimes J_m$. Conversely
Lemma~\ref{rrlift} supplies the restriction with $M_F$. Carrying
$J_m$ through unchanged proves sufficiency for all $m$.

For uniqueness choose any nonzero slice combination $p_0\in P$.
In the displayed model it is invertible, and the space
$P p_0^{-1}$ is the matrix algebra representing $F$.
Under an equivalence $P\mapsto A_1 P B_1$ this space is conjugated
by $A_1$. The slice basis itself has no effect. Thus its algebra
isomorphism class recovers the field independently of all choices.
\end{proof}

For example let the affine scheme be given by
$(x^2-2)(x^2-3)=0$ over $\mathbb Q$. At the smallest dimension
there are exactly two catalyst classes, as the two quadratic fields
are nonisomorphic. To check this directly, the square of
$u+v\sqrt2$ with $u,v\in\mathbb Q$ can be $3$ only if $uv=0$,
and neither $3$ nor $3/2$ is a rational square. For two separate
affine schemes $x^2=2$ and $y^2=3$, however, using the same
catalyst on both requires a common field of degree four. The
distinction between alternative choices of a point and simultaneous
choices of points survives at every positive power.

\subsection{Minimizing rank, geometric rank and asymptotic rank}

Set $\widetilde{\mathrm R}_k(C)=
\lim_{a\to\infty}\mathrm R_k(C^{\otimes a})^{1/a}$ for a nonzero
tensor. The limit exists by submultiplicativity. For the broader
study of asymptotic rank via polynomial equations see \cite{rrAsym}.
In our setting the relevant estimates can be obtained just from
interpolation and flattenings. We include proofs of the multiplication
bounds in the special cases used here, in the tradition of
Winograd and Alder--Strassen \cite{rrWin,rrAS}.

\begin{lemma}\label{rrcost}
If the third slice space of $C$ has dimension $c$ and least nonzero
matrix rank $s$, then $\mathrm R_k(C)\ge s+c-1$. If $F/k$ is a
degree-$d$ extension in characteristic zero, then
\[
 \mathrm R_k(M_F)=2d-1,\quad
 \mathrm R_{\overline k}(M_F)=d,\quad
 \widetilde{\mathrm R}_k(M_F)=d .
\]
\end{lemma}

\begin{proof}
The third vectors of a minimum decomposition span the third support.
Choose $c-1$ independent ones and a nonzero functional on the
support killing them. It produces a nonzero slice, since the
flattening restricted to the dual of the support is injective.
The remaining summands must provide a matrix of rank at least $s$.
For $M_F$ every nonzero slice is invertible, giving $2d-1$.

For the corresponding upper bound it is convenient to treat
$A=F^{\otimes_k a}$ for all $a\ge1$. Write $n=d^a$.
Separability gives $A\otimes_k\overline k\simeq\overline k^n$,
by splitting each field factor. The $n$ coordinate evaluations
are pairwise distinct on $A$, since $A$ spans its scalar extension.
The equality of two evaluations cuts out a proper $k$-linear
subspace. Since $k$ is infinite, choose $v\in A$ outside their
finite union. Then $1,v,\ldots,v^{n-1}$ form a basis by the
Vandermonde determinant after splitting. Represent both inputs by
polynomials of degree below $n$. Evaluate at $2n-1$ distinct points
of $k$, multiply in each coordinate, interpolate and evaluate the
product polynomial at $v$. All steps other than the $2n-1$
scalar multiplications are linear. Thus the multiplication tensor
of $A$, which is $M_F^{\otimes a}$, has rank at most $2n-1$
and at least $n$ by the flattening. This gives the asserted limit.
Over $\overline k$ the split algebra has diagonal multiplication,
giving the geometric rank already at $a=1$.
\end{proof}

\begin{corollary}\label{rrallcosts}
In \eqref{rrmixed} the minimum rank of a working catalyst over $k$
is $2d-1$ when $d<\infty$. The minimizers are exactly the
$M_F$ in Theorem~\ref{rrrigid} with $m=1$ up to equivalence.
The minima of geometric rank, geometric border rank, and asymptotic
rank over $k$ are all $d$. If $T$ has slice dimension $r$ and
admits a rank-$r$ decomposition over any degree-$d$ extension $F/k$, then for all $a$
\[
 r^a\le \mathrm R_k(T^{\otimes a})\le (2d-1)r^a,\qquad
 \widetilde{\mathrm R}_k(T)=r.
\]
\end{corollary}

\begin{proof}
Theorem~\ref{rrcattheorem} gives $s,c\ge d$, so equality with the
least possible rank in Lemma~\ref{rrcost} requires $s=c=d$.
Theorem~\ref{rrrigid} then gives $m=1$. The other lower bounds
follow by flattening, including after extending scalars or taking
powers. The same multiplication tensor attains them. Finally lift
the rank-$r^a$ decomposition by Lemma~\ref{rrlift} and contract the
returned $M_F$ to $1$ by three linear forms. Such a contraction
exists by selecting any nonzero coordinate and rescaling. This
makes $T^{\otimes a}$ a restriction of $\Delta_{r^a}\otimes M_F$,
proving the bound.
\end{proof}

For Theorem~\ref{rrreal} over $\mathbb R$, the degree is one on
positive instances and two on negative instances. Thus the latter
admit a unique catalyst of minimum rank up to equivalence, given by
complex multiplication over $\mathbb R$. Its rank is three and all
its supports have dimension two. The fixed-power problem of deciding
whether the rank-three catalyst can be replaced by one of rank at
most two on this family is $\exists\mathbb R$-complete. Hardness
follows from the same reduction. For membership one can use the
rank test on the target, or express the restriction directly by
existential equations with a catalyst of format $2\times2\times2$
written as two terms, requiring that at least one entry be nonzero.

In this real example we can also retain some of the savings of the
specified real squares in the finite-power upper bound. In the
complex decomposition use the $r-1$ real matrix slices together with
the complex square supplied by \eqref{rrbound}. The third vectors
need not be real. At power $a$ there are $(r-1)^a$ terms in which
both matrix factors are real. Taking real parts preserves each as
at most one term by taking the real part of its third vector.
The real part of any other complex simple tensor has real rank at
most three. Indeed expand its first two vectors in the basis
$1,i$ of $\mathbb C$ over $\mathbb R$ and use three scalar
products to multiply two such coordinates, then multiply by the
third coordinate and take the real part as a linear functional on
the product. Explicitly the products of $a_1+ib_1$ and $a_2+ib_2$
use $a_1a_2,b_1b_2,(a_1+b_1)(a_2+b_2)$, each with identical
linear forms on the two inputs. Thus the bound even preserves
the square constraint. On negative instances we obtain
\[
 r^a<\mathrm R_{\mathbb R}(T^{\otimes a})
      \le 3r^a-2(r-1)^a.
\]
At $a=1$ the direct rank-two slice is better. The displayed estimate
is useful at large powers, where expanding the rank-$(r+1)$
decomposition term by term incurs a larger exponential base.

\section{Prescribing the degree despite local solutions}\label{rrlocal}

We now prescribe the lower bound in Theorem~\ref{rrcattheorem} by
arithmetic. A single equation $x^d=2$ already gives least degree $d$
by Eisenstein's criterion. Such an equation fails over the $2$-adic
field. We instead ask for solutions everywhere locally, including
over the rings of integers, and for a compact tensor description
with small coefficients. The construction allows all positive prime
powers to be imposed at the same time.

\begin{theorem}\label{rrarbitrary}
For every integer $d\ge2$ there are integral tensors $\Delta_r,T$,
all entries in $\{-1,0,1\}$ and all mode dimensions
$O((\log d)^2)$, with the following properties.
\begin{enumerate}
\item The restriction $\Delta_r\to T$ exists over $\mathbb R$,
over $\mathbb Z_p$ and $\mathbb Q_p$ for every prime $p$, and
over every finite commutative ring with identity. Over each
completion of $\mathbb Q$ the rank at power $a$ is $r^a$.
\item For every finite extension $K/\mathbb Q$, equality
$\mathrm R_K(T^{\otimes a})=r^a$ at any positive power implies
$d\mid[K:\mathbb Q]$. There is an extension of degree $d$ giving
equality simultaneously at all powers.
\item Over $\mathbb Q$, at every positive power the simultaneous
minimum support dimensions of a catalyst are $(d,d,d)$ and its
least possible rank is $2d-1$. The least nonzero matrix rank in
the third slice space of any working catalyst is divisible by $d$.
One catalyst attains all minima for every power.
\item The rank over $\mathbb Q$ is $r+1$ at one copy and strictly
greater than $r^a$ at all positive powers, while the asymptotic
rank over $\mathbb Q$ and the geometric border rank are $r$.
\end{enumerate}
The construction is deterministic in polynomial bit time given
the prime factorization of $d$.
\end{theorem}

There are two size constraints. For a high power of a small prime
we need many independent classes whose defining integers together
have a short description. For a large prime of small exponent we
need a description of all the local choices without enumerating
the residue classes of exponents. The first constraint leads to
a sequence of consecutive integers, the second to binary exponents.

\subsection{Independent radicals}

We use an elementary form of the argument of Kummer theory. If a
field $L$ of characteristic zero contains a primitive $\ell$-th root
of unity for a prime $\ell$, and $x_1,\ldots,x_m$ are independent
in $L^*/L^{*\ell}$ over $\mathbb F_\ell$, then
\begin{equation}\label{rrkummer}
 [L(\sqrt[\ell]{x_1},\ldots,\sqrt[\ell]{x_m}):L]=\ell^m.
\end{equation}
To see this, adjoining a root gives a splitting field whose group
embeds in the group of $\ell$-th roots of unity by its action on
the chosen root. The degree is therefore one or $\ell$. Inductively
suppose the first $j$ adjunctions have degree $\ell^j$ in total.
Their group is then the entire product of $j$ such cyclic groups,
since it injects into that product and has the same order. Monomials
in the chosen roots with exponents from $0$ through $\ell-1$ are
a basis with pairwise distinct characters for this group. If a
root $v$ of $x_{j+1}$ were already in the field, then
$\sigma(v)/v$ would be an $\ell$-th root of unity for every
$\sigma$. The expansion in that basis forces $v$ to be an
$L$-multiple of one monomial. Taking its $\ell$-th power contradicts
independence. This proves \eqref{rrkummer} by induction.

For comparison, suppose several inputs to \eqref{rrmixed} come
from the affine equations $x_i^\ell=a_i$ over such an $L$ with
$a_i\ne0$. For a nonempty sublist $J$ write $d(J)$ for its least
common degree and put $d(\varnothing)=1$. Then
\[
 \log_\ell d(J)=
 \dim_{\mathbb F_\ell}\langle [a_i]:i\in J\rangle .
\]
A basis of the indicated span gives the lower bound by
\eqref{rrkummer}, and adjoining roots for it supplies roots of all
the other elements by the relations in the quotient. For instance,
for any two sublists indexed by $J,K$,
\[
 d(J\cup K)d(J\cap K)\le d(J)d(K).
\]
Indeed the span on the intersection is contained in the intersection
of the two spans. This inequality concerns sharing one catalyst
among restrictions. It may be strict even with disjoint lists,
as for $2$ and $8$ in the rational square-class group. This
description will be modified by allowing a small number of shared
classes to be chosen as part of a solution.

\begin{lemma}\label{rrprogression}
For $m\ge3$ one can find distinct primes $p_i>m$ and a positive
integer $N_0$ such that
\[
 v_{p_i}(N_0+j)=
 \begin{cases}1&i=j,\\0&i\ne j,\end{cases}
 \qquad 1\le i,j\le m.
\]
One can take $p_i\le16m^3$ and $N_0$ with $O(m)$ digits in base $m$.
For every prime $\ell$ the numbers $x_i=N_0+i$ are independent in
$L^*/L^{*\ell}$ for $L=\mathbb Q(\zeta_\ell)$.
\end{lemma}

\begin{proof}
Set $t=8m^3$. The central binomial coefficient $\binom{2t}{t}$
is at least $2^t$ by its product representation. The exponent of
$p$ in it is a sum of differences
$\lfloor2t/p^a\rfloor-2\lfloor t/p^a\rfloor$ for $p^a\le2t$,
each zero or one. Its entire $p$-part is thus at most $2t$.
The number of primes up to $2t$ is at least
$t/\log_2(2t)\ge 2m$, using $4+3\log_2 m\le4m^2$.
Select $m$ of them larger than $m$. Require
$N_0+i\equiv p_i\bmod p_i^2$ for all $i$ and take the Chinese
remainder representative in $[M,2M)$ for $M=\prod_i p_i^2$.
The required valuations follow because the differences $i-j$
are smaller than every $p_i$ in absolute value. The bound
$M\le(16m^3)^{2m}$ gives the digit estimate. Enumeration by trial
division and the Chinese remainder computation take time polynomial
in $m$.

If $\prod_i x_i^{a_i}$ is an $\ell$-th power in $L$, take its norm
to $\mathbb Q$ and apply $v_{p_i}$. We obtain
$\ell\mid [L:\mathbb Q]a_i$. The degree divides $\ell-1$ and
hence all $a_i$ are divisible by $\ell$. The norm argument works
also if one of the chosen primes equals $\ell$.
\end{proof}

\subsection{A shared list of local classes}

Fix $\ell^e$ exactly dividing $d$, with $e>0$. Define
\[
 b=\begin{cases}3&\ell=2,\\2&\ell\text{ odd},\end{cases}
 \qquad m=e+b,\qquad w=\lceil\log_2\ell\rceil.
\]
Take the numbers $x_i$ of Lemma~\ref{rrprogression}. Introduce
shared variables $B_1,\ldots,B_b$, individual $y_i$, and variables
$\epsilon_{ijh}$ satisfying $\epsilon_{ijh}^2=\epsilon_{ijh}$.
The equations for this prime are
\begin{equation}\label{rrselector}
 x_i=y_i^\ell
 \prod_{j=1}^b\prod_{h=0}^{w-1}
  \bigl(1+\epsilon_{ijh}(B_j^{2^h}-1)\bigr),
 \qquad 1\le i\le m .
\end{equation}
Over any field these say $x_i=y_i^\ell\prod_j B_j^{a_{ij}}$
with the binary choices $0\le a_{ij}<2^w$. The possibility of
exponents at least $\ell$ changes none of the arguments. Use
disjoint variables for the different primes dividing $d$ and take
all these systems together.

\begin{lemma}\label{rrlocally}
The combined system has solutions in $\mathbb R$, in every
$\mathbb Z_p$ and in every finite commutative ring with identity.
\end{lemma}

\begin{proof}
Over $\mathbb R$ take positive roots and set all selectors to zero.
Over $\mathbb Z_p$ first use $B_1=p$ and take $a_{i1}$ to be
$v_p(x_i)$ reduced to $0,\ldots,\ell-1$. The residual valuation
is a nonnegative multiple of $\ell$ and can be placed in $y_i$.
It remains to represent all unit parts modulo $\ell$-th powers
by the remaining $b-1$ choices. We detail the standard local
calculations, cf.\ \cite[Chapter II]{rrSerre}.

If $p\ne\ell$, take a lift of a generator of $\mathbb F_p^*$.
Modulo $\ell$-th powers in that cyclic group one exponent between
$0$ and $\ell-1$ suffices. A unit whose residue is an $\ell$-th
power has a unit root in $\mathbb Z_p$ by lifting the root with
invertible derivative. In detail, at precision $p^n$ a correction
by $cp^n$ changes the power modulo $p^{n+1}$ by
$\ell y^{\ell-1}cp^n$, allowing the next digit to be fixed.
This includes $p=2$ and odd $\ell$.

If $p=\ell$ is odd, divide a given unit by the $\ell$-th power of
a lift of its residue, leaving an element of $1+\ell\mathbb Z_\ell$
by Fermat's theorem. Take $B_2=1+\ell$. Dividing by a suitable
power $B_2^a$, $0\le a<\ell$, leaves a unit congruent to one
modulo $\ell^2$. Every such unit is an $\ell$-th power. Starting
with the approximation $1$, multiply a current root by
$1+c\ell^n$ for $n=1,2,\ldots$ and use
\[
 (1+c\ell^n)^\ell\equiv
 1+c\ell^{n+1}\pmod{\ell^{n+2}}.
\]
This binomial congruence fixes each successive digit and the root
sequence converges.

Finally, for $p=\ell=2$ take $B_2=3$, $B_3=5$. Their products with
exponents zero or one exhaust the four odd residues modulo eight.
Every element of $1+8\mathbb Z_2$ is a square by the same successive
correction with $n\ge2$, since
$(1+c2^n)^2\equiv1+c2^{n+1}\bmod 2^{n+2}$. All constructions use
integral choices and permit different exponents for each $i$.

For a ring of finite characteristic $n\ge2$ reduce the integral
solutions at primes dividing $n$ to the corresponding prime powers
and combine coordinatewise modulo $n$. Apply the unital map from
$\mathbb Z/n\mathbb Z$ to the ring. The zero ring has the trivial
solution. This argument in fact covers arbitrary commutative rings
of positive characteristic.
\end{proof}

\begin{lemma}\label{rrglobally}
Every number field $K$ with a point of the combined system satisfies
$d\mid[K:\mathbb Q]$. Some field of degree exactly $d$ has a point.
\end{lemma}

\begin{proof}
For a fixed $\ell$, discard unused zero $B_j$ by setting them to
one. No selected factor can vanish since $x_i\ne0$. Over $K$
adjoin $\zeta_\ell$ and one $\ell$-th root of each $B_j$, obtaining
a field $K'$. The first adjunction has degree prime to $\ell$ and
each subsequent one has degree one or $\ell$ by the splitting-field
argument for \eqref{rrkummer}. Consequently
\[
 v_\ell([K':\mathbb Q])\le v_\ell([K:\mathbb Q])+b .
\]
But $K'$ contains a root of every $x_i$ by \eqref{rrselector}.
By Lemma~\ref{rrprogression} and \eqref{rrkummer} this forces
$v_\ell([K':\mathbb Q])\ge m$. Thus $\ell^e$ divides $[K:\mathbb Q]$
for each prime separately, proving the product bound.

Conversely put $B_j=x_j$ for $1\le j\le b$. For these rows set
$y_j=1$ and select just the corresponding first binary digit.
For the other $e$ rows use zero selectors and adjoin one $\ell$-th
root of each $x_i$. This requires total degree at most $\ell^e$
for this prime even without adjoining roots of unity. Doing this
successively for every prime gives a field of degree at most $d$.
The divisibility just proved forces equality.
\end{proof}

\subsection{The size of the arithmetic description}

Set $L_0=\lceil\log_2 d\rceil$. We transform the arithmetic system
into $O(L_0)$ quadratic equations with $O(L_0)$ variables and a total
of $O(L_0)$ nonzero terms. Here coefficients will all be $1$ or
$-1$. This precision about the list of terms matters for bounding
the dimensions of the tensor.

For a single prime generate $0,1,\ldots,m$ by variables for successive
additions of the constant one. Generate $N_0$ by evaluating its
base-$m$ digits in Horner order. Each step requires one multiplication
by the variable for $m$ and one addition of a digit from the list.
This costs $O(m)$ operations by Lemma~\ref{rrprogression}. Form the
$x_i$ by further additions. Repeated squaring generates the powers
of each $B_j$ once for use in all rows. Record each selector equation
and each selected factor, and form the products in a chain. Repeated
squaring and binary multiplication likewise generate $y_i^\ell$.
The cost is $O(mw)$ as $b\le3$.

Use a fresh variable and a defining equation at each operation,
making an extra copy by a linear equation if an addition would
otherwise introduce coefficient two. A repeated variable in a
multiplication simply contributes one square. Constants can also
be given their own variables before addition. Thus every equation
has boundedly many distinct monomials of coefficient $\pm1$.
Substitution recovers the initial system over any commutative ring,
and every solution extends to the intermediate variables by
evaluation. Since $m=e+b\le4e$ and $w\le 2\log_2\ell$,
\[
 \sum_{\ell^e\parallel d} mw
   \le 8\sum_{\ell^e\parallel d} e\log_2\ell=8\log_2 d .
\]
The bound includes the binary choices, even for a single large
prime. The only use of the large integers $N_0$ in preparing this
description is to read their digits after the Chinese remainder
computation.

\subsection{An integral slice space with a prescribed pivot}

The symmetric construction of \eqref{rrchart} gives a direct
translation over characteristic-zero fields. To retain the small
alphabet, the local rings and the dimension bound simultaneously,
we give another translation. Its slices need not be symmetric.
The symmetry needed in extraction will hold after fixing a pivot.

Use $I$ for the variables together with a fresh letter $u$
representing one. Homogenize to degree two with $u$, and replace each
monomial by a matrix coordinate $H_{ij}$ in a fixed ordering on $I$.
Add the equations $H_{ij}-H_{ji}=0$ for all unordered distinct pairs.
Index all resulting forms by a set $J$, writing them as
$\sum_{i,j\in I} b_{hij}H_{ij}$, $h\in J$. Let
$J_{ij}=\{h:b_{hij}\ne0\}$. The row and column index set is now
the disjoint union $\{0\}\sqcup I\sqcup J$, with $0$ a new letter.
Use the following list of integral matrices.
\begin{enumerate}
\item Include
$D_0=E_{00}+E_{u0}+E_{0u}$ and all $E_{i0},E_{0i}$ with
$i\in I\setminus\{u\}$.
\item For $i,j\in I$ include
\[
 P_{ij}=
 \left(e_i+\sum_{h\in J_{ij}}e_h\right)
 \left(e_j-\sum_{h\in J_{ij}}b_{hij}e_h\right)^{\mathsf T}.
\]
\item Include once each matrix unit in the support of a $P_{ij}$
with at least one index in $J$, excluding every $E_{hh}$ with
$h\in J$.
\end{enumerate}
Let $\mathcal H$ denote their span and $T$ the tensor with these
$r$ matrices as slices. They are independent over every field.
Indeed the coordinate $00$ gives the coefficient of $D_0$, its
free row and column entries give the other coefficients of the first
list, and the submatrix on $I^2$ gives those of all $P_{ij}$.
The remaining distinct units are independent. The entries belong
to the required alphabet. The side length is $O(L_0^2)$ from the
number of symmetry equations. For the number of slices, the added
symmetries contribute at most one occurrence to each ordered pair.
Writing $n_{ij}$ for all other occurrences we have
$\sum n_{ij}=O(L_0)$ and
\[
 \sum_{i,j\in I}(1+|J_{ij}|)^2
 \le \sum_{i,j\in I}(2+n_{ij})^2=O(L_0^2),
\]
using $\sum n_{ij}^2\le(\sum n_{ij})^2$. This bounds the number of
units needed in the final list as well as the number of $P_{ij}$.

Each $H\in\mathcal H$ satisfies
\begin{equation}\label{rrslack}
 \begin{aligned}
 H_{u0}=H_{0u}&=H_{00},&
 H_{h0}=H_{0h}&=0\qquad(h\in J),\\
 H_{hh}&=-\sum_{i,j\in I} b_{hij}H_{ij}
             &&\qquad(h\in J).
 \end{aligned}
\end{equation}
In particular the last identities track the old equations on the
new diagonal. Given any solution over a commutative ring with
identity, form a vector $z$ with entries one at $0,u$, the variable
values on $I\setminus\{u\}$, and zero on $J$. Then $zz^{\mathsf T}$
belongs to the span with coefficient one at $D_0$. To see this,
match the $I^2$ submatrix by the $P_{ij}$ and the initial row
and column by the first list. The diagonals on $J$ already vanish
by the equations. The final list supplies every unit needed to
cancel the remaining entries. Thus the replacement of $D_0$ by
$zz^{\mathsf T}$ is an invertible shear over the ring. All the
resulting matrices are outer products. Mapping the first two
vectors of each diagonal summand to its two factors, and making
the inverse basis change in the third mode, gives a restriction
$\Delta_r\to T$ over that ring. Over a field the full third
flattening proves equality of ranks at threshold, also after
taking powers.

This proves the local assertions of Theorem~\ref{rrarbitrary} by
Lemma~\ref{rrlocally}, and supplies the required degree-$d$
extension by Lemma~\ref{rrglobally}. In every field $D_0$ has
rank two and all other slices have rank one, giving a one-copy
upper bound $r+1$. The dimensions and the construction time follow
from the preceding estimates.

\subsection{Extraction without global symmetry}

We finish by showing that the extra entries permitted by the final
list do not reduce the catalyst cost. The pivot here is fixed by
the functional $\lambda(H)=H_{00}$. This removes the need to find
a diagonal pivot by block symmetry.

\begin{lemma}\label{rrsparseextract}
Work over any characteristic-zero field $k$. Suppose that
$\Delta_{r^a}\otimes C\to T^{\otimes a}\otimes C$ for some $a\ge1$.
With $s$ the least nonzero matrix rank in the third slice space $P$
of $C$, there is a commutative unital $k$-subalgebra
$E\subseteq\operatorname{Mat}_s(k)$ of dimension at most $\dim P$
such that the system \eqref{rrselector} for all primes together
has a solution in every residue field of $E$.
\end{lemma}

\begin{proof}
Reuse the catalyst to work at a multiple $A\ge s^2$ of $a$.
Apply Lemma~\ref{rrminimum} to $\mathcal H^{\otimes A}$ with
$\mu=\lambda^{\otimes A}$. The resulting block matrix $Y$ has
rank $s$ and nonzero block $p_0$ at the two all-zero words,
denoted $o,o$. That block belongs to $P$ and hence has rank $s$.
Use a nonsingular minor of it to compress every block by the same
pair of left and right maps so that $p_0$ becomes $I_s$. Write
$P'$ for the compressed slice space, and $Z$ for the compressed
matrix. Its rank remains $s$, since the pivot gives this lower
bound and the two maps cannot increase rank. Elimination of the
pivot gives
\[
 Z_{\alpha\beta}=R_\alpha Q_\beta,\qquad
 R_\alpha=Z_{\alpha o},\qquad Q_\beta=Z_{o\beta},\qquad
 R_o=Q_o=I_s.
\]
Indeed subtracting $Z_{\alpha o}$ times the pivot block row from
each other block row leaves zeros in the pivot column, so the
remaining rows vanish by rank.

All relations \eqref{rrslack} hold for $Z$ in each position, with
all other row and column letters fixed, because compression is
linear and identical on the blocks. Applying the relations at
$(\alpha,o)$ shows that $R_\alpha$ vanishes if any letter lies
in $J$, and replacing $u$ by $0$ anywhere does not change it.
The same statements hold for $Q_\beta$. Hence every block with
a diagonal letter pair $(h,h)$ from $J$ vanishes. The last
relations in \eqref{rrslack} now imply every original linear
equation on $I^2$, including the added symmetries, in each position.

At position $\nu$ use the symmetry between $i\in I$ and $u$ with
all other letters zero. It gives
\[
 R_{o[\nu:i]}=Q_{o[\nu:i]}=:X_i^{(\nu)},\qquad
 X_u^{(\nu)}=I_s .
\]
The symmetry between $i$ and $j$ shows that the $X_i^{(\nu)}$
commute within this position. The remaining equations give a
solution of the homogenized system in these matrices with $u=I_s$.
For a general row word with $\alpha_\nu=i\in I$, insert $u$
in the column word $o$ at $\nu$, exchange $i,u$ there, and erase
the resulting row $u$. This gives
\[
 R_\alpha=R_{\alpha[\nu:0]}\,X_i^{(\nu)} .
\]
The insertion is valid because $Q_{o[\nu:u]}=I_s$, and the exchange
uses a symmetry on $I^2$ with all other letters held fixed.

The span of ordered products selecting one matrix at each of the
first $j$ positions is thus contained in $P'$, by resetting in
reverse order. These spaces increase from $kI_s$ at $j=0$, since
$u$ supplies the identity at every position. They have dimension
at most $s^2$, so two successive spaces agree for some
$1\le j\le A$. As in Theorem~\ref{rrcattheorem}, the earlier space
is stable under right multiplication by every matrix at position
$j$. It contains the unital algebra $E$ generated at this position.
This algebra is commutative and has dimension at most $\dim P'$.
The coordinates at $j$ solve the quadratic equations in $E$.
Reducing to any residue field and substituting out the intermediate
variables gives the required arithmetic solution.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{rrarbitrary}]
A rank-$r^a$ decomposition over a number field $K$ is a restriction
with a scalar catalyst. Lemma~\ref{rrsparseextract} with $s=1$
gives a solution in $K$ itself. Lemma~\ref{rrglobally} forces
$d\mid[K:\mathbb Q]$. In particular equality cannot hold over
$\mathbb Q$ at any power.

For a rational catalyst apply Lemma~\ref{rrsparseextract} over
$\mathbb Q$. All the residue fields have degrees divisible by $d$.
The simple factors of $\mathbb Q^s$ as an $E$-module therefore
have dimensions divisible by $d$, giving $d\mid s$. The first
two supports are at least $s$, and the third is at least $\dim E$,
which is at least the degree of any residue field. Hence all are
at least $d$, and Lemma~\ref{rrcost} gives the rank lower bound
$2d-1$. The field of degree $d$ constructed in
Lemma~\ref{rrglobally} supplies a multiplication tensor attaining
these bounds by Lemmas~\ref{rrlift} and \ref{rrcost}.
Corollary~\ref{rrallcosts} gives asymptotic rank $r$, and the
extension-field decomposition and flattening give geometric border
rank $r$. The one-copy upper bound from $D_0$ finishes the proof.
\end{proof}

In particular choosing $d=2^n$ gives support requirements $2^n$
with dimensions $O(n^2)$. Choosing a large odd prime instead gives
the same logarithmic size bound with a prime divisibility constraint
on every admissible minimum slice rank. The two choices distinguish
the number of independent small radicals from the order of one
radical. In both cases all finite reductions admit the restriction.
The obstruction can be seen in the degrees of fields supporting
the missing rank-one matrix, even though it disappears in the
asymptotic rank.

\section{From a rank-one section to an additive gap}\label{sec:gap}
The pencil of Section~\ref{sec:pencil} changes rank by one. A root count
can force high degree despite that small jump. Here we ask a different
question. Can we make the negative instances miss the threshold by a
prescribed integer, while retaining an exact decomposition on the
positive instances? The following construction replaces the extra
point of the pencil by a collection of Boolean evaluations. We will
control an entire range of matrix ranks in the slice space.

For a matrix space $W$ over $K$ write
\[
 \mu_K(W)=\min\{\rk M:0\ne M\in W\}.
\]
In this part $r$ is the dimension of $W$, and the tensor format is
$N\times N\times r$. There is no requirement that $N=r$.

\begin{theorem}[Additive gap]\label{thm:gap}
Fix a positive integer $s$. There is a deterministic polynomial-time
reduction from graph three-colorability to an integer tensor $T$ with
$r$ independent symmetric slices spanning $W$, as follows.
\begin{enumerate}
\item On a positive instance $W$ has a basis of matrices $vv^{\mathsf T}$
with $v\in\{0,1\}^N$. The tensor has rank $r$ over $\QQ$.
\item On a negative instance $\mu_{\CC}(W)\ge s+1$ and
$\brk(T)\ge\bcrk(T)\ge r+s$ over $\CC$. On such inputs the distance
from $T$ to the complex border cactus locus at threshold $r+s-1$,
divided by $\|T\|_F$, is at least $\epsilon_s/(2N\sqrt r)$ for a
computable $\epsilon_s>0$ independent of the graph.
\item For every $a\ge1$ the same rank alternatives hold for grouped
powers with $r$ replaced by $r^a$. The lower bounds allow arbitrary
summands. In particular the alternatives hold also for ordinary and
Euclidean border rank over $\RR$.
\end{enumerate}
For a graph on $m$ vertices, after padding to $m\ge
\lfloor\log_2s\rfloor+2$, the one-copy construction takes
$m^{O(\log(s+1))}$ bit operations, with an absolute implicit constant.
A construction with the same exponent over each fixed finite field
has the same basis alternative, and the negative rank bounds hold
even over its algebraic closure.
\end{theorem}

The field in the finite-field assertion is chosen before computing
bases. Reducing an arbitrary integer basis modulo a prime need not
preserve its independence. The distance statement concerns the
characteristic-zero construction only.

\subsection{Two different gaps}
A rank-one matrix in a prescribed subspace gives only one direction.
To obtain a length-$r$ tensor decomposition at full slice rank we
need $r$ independent directions. Guruswami, Ren and Tang
\cite[Theorems 1.1 and 1.2, Remark 3.13]{gapGRT} study the promise
of minimum nonzero matrix rank one versus large minimum rank.
They obtain a construction with logarithmic dependence in the
exponent in characteristic two and a construction with linear
dependence for general fixed finite fields. We use the moment
matrix idea in that work. The additional requirement here is a
spanning statement conditional on just one solution. We also need
to exclude cancellation over infinite fields. Our argument uses
a selector from \cite{Ganz}, a rank plateau forced by divisibility
of squarefree monomials, and a pair of degree budgets. The costs of
the two sides are tracked separately. The proof, including the
small-rank classification, is given below.

The matrix and tensor conclusions have different strengths. In
the matrix problem the positive optimum is one, so the gap gives
arbitrarily large constant factors. In the tensor problem the
positive optimum grows with the input. A constant addition there
gives no constant ratio. The following bound explains exactly
where the addition arises.

\begin{lemma}[A contraction bound]\label{lem:contraction}
Over an algebraically closed field, suppose the third slice space
$W$ of $T$ has dimension $r$, equal to the third dimension. Then
\[
 \bcrk(T)\ge r+\mu_K(W)-1 .
\]
More precisely, every tensor with third dimension $r$ and border
cactus rank at most $q\ge r$ has a nonzero third-mode functional
whose contraction has matrix rank at most $q-r+1$.
\end{lemma}
\begin{proof}
For ordinary decompositions one can annihilate $r-1$ third vectors
by a nonzero functional. This is the elementary mechanism behind
substitution, for which see also the border version in \cite{gapLM}.
To treat a finite scheme $Z$ of length at most $q$ on the Segre,
put $A=H^0(Z,\mathcal O_Z)$. Each of the three restricted line
bundles of linear forms is trivial, since $A$ is a finite product of
Artinian local rings. Using these trivializations, a tensor in the
span of $Z$ can be written as the trilinear form
\[
 (a,b,c)\longmapsto \varphi\bigl(f(a)g(b)h(c)\bigr)
\]
for linear restriction maps $f,g,h$ into $A$ and a linear functional
$\varphi$ on $A$. Indeed, restriction of a trilinear form on the
Segre uses multiplication of these three sections. The functional
defined by the tensor kills its kernel and extends from its image
to $A$ by linear algebra.

If $h$ has a kernel, a nonzero vector therein suffices. Otherwise,
$\dim A\ge r$. Take a composition series of $A$ as a module over
itself. Its factors are residue fields, all one-dimensional, so
there is an ideal $J$ of codimension $r-1$. Some $c\ne0$ satisfies
$h(c)\in J$. The contracted bilinear form factors through the map
$a\mapsto f(a)h(c)$ into $J$, of rank at most
$\dim A-r+1\le q-r+1$. Finally the existence of such a contraction
is closed in the tensor. Impose the minors on the contraction and
project out the projective coordinates $[c]$. This projection is
proper. Closure proves the more precise statement. If $T$ has
independent slices the contraction cannot be zero, giving the bound.
A scheme of length less than $r$ cannot have full flattening rank,
and the same is true of its limiting spans.
\end{proof}

\begin{proposition}[Several contractions at once]\label{prop:flag}
In the setting of the second assertion of Lemma~\ref{lem:contraction}
there is a complete flag $E_1\subset\cdots\subset E_r$ in the dual
third space such that for every $1\le i\le r$ the contractions by
$E_i$ have a common column space of dimension at most $q-r+i$,
and a common row space of dimension at most $q-r+i$.
\end{proposition}
\begin{proof}
For a scheme of length $q'\le q$ use an increasing chain of ideals
$J_i$ of dimensions $\max(0,q'-r+i)$ from a composition series.
The preimages under $h$ have dimension at least $i$ and are
nested, so choose the flag successively inside them. For $c\in E_i$
the column vectors all belong to the image of
\[
 J_i\longrightarrow ( \operatorname{dom} f)^*,\qquad
 z\longmapsto [a\mapsto\varphi(f(a)z)] .
\]
The other side uses $g$ instead. The bounds on the joint column
and row spans are minors of concatenated contraction matrices in
each flag chart. The flag variety is projective, so the existence
of one flag satisfying all the bounds is closed.
\end{proof}

This flag version can detect more than the minimum rank.
For example, let $W$ be the span of the identity matrix of size
$u\ge3$ and $E_{11}$. The minimum is one. Using $i=r=2$ in
Proposition~\ref{prop:flag} gives $q\ge u$ from the joint column
space. Equality follows by using the $u$ diagonal units.
In general the intermediate steps compare subspaces of fixed
dimension with small joint supports.

\section{A selector and filtered spaces of functions}\label{sec:selector}
\subsection{Partial assignments}
Let $G$ be a simple graph on $m$ vertices. Three-colorability is
NP-complete \cite{gapGJS}. Make two lists of $m$ ordinary parts,
one part per vertex in each list, and a selector part. Each ordinary
part has three genuine colors and a dummy as labels. The selector
has two labels. Within a part distinct labels are incompatible.
Within a list the only other prohibited pairs are equal genuine
colors at adjacent vertices. Across the two lists everything is
compatible. Selector $b$ is incompatible with precisely the dummies
of list $b$ among ordinary labels. These rules define a graph of
compatible pairs.

Let $\Omega$ be its set of cliques, including the empty clique.
Elements of $\Omega$ are partial assignments. A full assignment
meets every part. It specifies a coloring on the selected list,
and conversely a coloring gives full assignments with either
selector. Write $x_i$ for the indicator of label $i$ and put
\[
 g_P=1-\sum_{i\in P}x_i
\]
for a part $P$. This is the indicator that $P$ was missed. For a
clique $S$, let $x_S=\prod_{i\in S}x_i$ with $x_\varnothing=1$.
In increasing order of size the evaluation matrix between cliques
and these monomials is triangular with unit diagonal. Hence they
form a basis of $K^\Omega$ over every field. Products are computed
by union, with a nonclique giving zero.

\begin{lemma}[Affine span of full assignments]\label{lem:affinespan}
If $G$ is colorable, the affine-linear functions of the indicators
vanishing on every full assignment are spanned by the $g_P$.
\end{lemma}
\begin{proof}
Fix a coloring on the selected list and put dummies throughout the
inactive list. Changing just one inactive dummy to any genuine color
preserves compatibility. Equality of the two evaluations forces
equality of the coefficients in that part. Either list can be
inactive. Now put a coloring on both lists and toggle the selector.
Its two coefficients must also agree. Evaluating once fixes the
constant coefficient and gives the asserted linear combination.
\end{proof}

The assertion is conditional on existence of a coloring. It is
precisely the reason to retain all partial assignments in the
ambient function space. Replacing them at the outset by unknown
full assignments would require computing the very set we wish
to detect.

\subsection{The two budgets}
Fix $s\ge1$ and use the integers
\[
 j=\lfloor\log_2s\rfloor,\qquad h=6(j+1),\qquad d=2h.
\]
Take $d$ independent copies of the compatibility problem, with
all labels from different copies compatible. In each copy use the
following list of functions, called generators in this section:
\[
 x_i\quad\text{of cost }0,\qquad
 z_{P,S}=g_P x_S\quad\text{of cost }|S|,\quad |S|\le j.
\]
The set $S$ is a clique of that copy. In particular $g_P$ itself
has cost zero. All generators are idempotent. Length counts
generator occurrences, including those of cost zero.

A list is admissible on one side if its length is at most $h$
and its total cost at most $j$. Denote by $\mathcal U$ the lists
admissible on one side, including the empty list. For a list $u$
write $[u]$ for its product function. We allow repetitions and
different names for the same product. Define
\[
 \mathcal F=\operatorname{span}\{[u][v]:u,v\in\mathcal U\}
 \subset K^{\Omega^d}.
\]
A longer list is called splittable if it admits a partition into
two admissible sides. In particular every product of at most $2h$
original labels is in $\mathcal F$. Let $\mathcal D$ be the span
of the products
\begin{equation}\label{eq:gaptest}
 \prod_{b=1}^{d}z_{P_b,S_b}^{(b)}
 \quad\text{whose lists are splittable}.
\end{equation}
The superscript specifies the copy. A tuple is valid when at least
one copy is full. Every generator of $\mathcal D$ vanishes on
every valid tuple.

For $\lambda\in\mathcal F^*$ annihilating $\mathcal D$ form the
symmetric matrix
\[
 H_\lambda(u,v)=\lambda([u][v]),\qquad u,v\in\mathcal U.
\]
Their space is $W$. This realizes $(\mathcal F/\mathcal D)^*$
injectively, since the entry functions span $\mathcal F$.
We may pad $G$ by isolated vertices so $m\ge j+2$. The product of
$j+2$ dummy indicators in distinct ordinary parts of one copy
belongs to $\mathcal F$ but is outside $\mathcal D$. Its degree
in that copy in the clique basis is $j+2$, whereas the expansion
of every product in \eqref{eq:gaptest} has degree at most $j+1$
there. Thus $r=\dim W>0$ even on a negative input.

\subsection{Why a single coloring gives a basis}
For a tuple $\omega$ let $v_\omega=([u](\omega))_{u\in\mathcal U}$.
Evaluation at $\omega$ has matrix $v_\omega v_\omega^{\mathsf T}$.
In particular each valid tuple gives a binary square in $W$.

\begin{proposition}\label{prop:gapspan}
If a coloring exists, these valid squares span $W$ over the ground
field.
\end{proposition}
\begin{proof}
Let $V_b=K^\Omega$ in copy $b$, and let $N_b$ be the subspace
vanishing on full assignments there. The functions in the ambient
tensor product vanishing on valid tuples form $\bigotimes_b N_b$.
Indeed the kernel of restriction to tuples full at copy $b$ has
the factor $N_b$ there, with every other factor unrestricted.
Intersect these kernels in product bases adapted to the subspaces.

Write $\pi_b$ for projection modulo constants. Since a full
assignment exists, $\pi_b$ is injective on $N_b$. In the quotient
let $U_b(c)$ be the image of the span of the original labels and
the $z_{P,S}$ of cost at most $c$. Let $D_b(c)$ denote the span of
just these latter generators before projection. We have
\[
 U_b(c)\cap\pi_b(N_b)=\pi_b(D_b(c)).
\]
Indeed take a representative vanishing on all full assignments.
Subtract its displayed $z$-terms. The remainder is affine-linear
and still vanishes on the full assignments, so use
Lemma~\ref{lem:affinespan}.

Let $\mathcal C$ consist of the nonnegative integer vectors
$(c_1,\ldots,c_d)$ admitting a partition into two sets of $h$
positions each, with each sum at most $j$. It is closed under
decreasing coordinates. Under $\pi=\bigotimes_b\pi_b$, a product
in $\mathcal F$ vanishes if it misses a copy. A surviving product
has exactly one generator in each copy, since its length is at
most $d$. Hence
\[
 \pi(\mathcal F)=
 \sum_{c\in\mathcal C}\bigotimes_b U_b(c_b).
\]
Intersecting this sum with $\bigotimes_b\pi_b(N_b)$ replaces each
$U_b(c_b)$ by its intersection with $\pi_b(N_b)$. To justify
distributing the intersection, choose in each quotient a basis
simultaneously adapted to the increasing filtration $U_b(c)$
and the single subspace $\pi_b(N_b)$. At each step first extend
the previous intersection basis to the next intersection, then
complete a basis for the step. New intersection vectors are
independent modulo the previous step. Extend once more to the
whole space. Both the sum and the subspace in question are now
spanned by subsets of a common tensor basis.

It follows that every $f\in\mathcal F$ vanishing on valid tuples
has the same projection as some element of $\mathcal D$. Both
belong to $\bigotimes_b N_b$, where $\pi$ is injective. Thus
$\mathcal D$ is exactly the vanishing subspace on valid tuples.
Taking annihilators proves the spanning assertion.
\end{proof}

\begin{example}
For $s=1$ we have $j=0$. The only new functions are the $g_P$.
A single test in \eqref{eq:gaptest} then asks whether a specified
part has been missed in each of the $d$ copies. For $s=2$ one
must also attach single labels. Otherwise two partial assignments
with exactly the same missing parts but different selected labels
could cancel on every test. The next section explains why
logarithmically many attached labels suffice for arbitrary $s$.
\end{example}

\section{Low-rank moment matrices without positivity}\label{sec:atoms}
The proof uses a flat extension argument in the spirit of
Laurent and Mourrain \cite{gapFlat}. Here a small rank bound forces
the requisite plateau. The underlying algebra consists of functions
on a finite set. Its idempotents allow us to work over arbitrary
fields with no positivity assumption. We first ignore the added
generators and all the tests \eqref{eq:gaptest}.

\subsection{Interpolation and a forced plateau}
\begin{lemma}\label{lem:bits}
On $q\ge1$ distinct Boolean patterns, polynomials of degree at most
$\lfloor\log_2 q\rfloor$ interpolate every function over any field.
Moreover at least one pattern can be isolated by a product of at most
that many literals $x_i$ or $1-x_i$.
\end{lemma}
\begin{proof}
If there is more than one pattern, split the patterns on a coordinate
on which they differ and retain a smaller nonempty class. Its size
is at most half the previous size. Iterating isolates a pattern.
The product of the chosen literals is its indicator on the given
set. Remove that pattern and start again on the remainder. Each
polynomial constructed this way is one on its chosen pattern and
zero on every later pattern. Their evaluation matrix is triangular
with diagonal ones.
\end{proof}

For $b\ge0$ let $F_b^0$ be the span of products of at most $b$
original labels across all copies. Write $H_b^0$ for the moment
matrix of $\lambda$ on those monomials, with entries
$\lambda(uv)$. Until stated otherwise it suffices that $\lambda$
be defined on $F_{2h}^0$, with $h\ge 2(j+1)$. The graph of
incompatibilities may be arbitrary for the next two results.

\begin{lemma}\label{lem:flat}
If $\rk H_h^0\le s$, every row of $H_{j+1}^0$ belongs to the span
of its rows of length at most $j$, and
$\rk H_j^0=\rk H_{j+1}^0$.
\end{lemma}
\begin{proof}
Otherwise a product $x_S$ of $j+1$ distinct indicators has a row
outside that span. Its $2^{j+1}$ divisors would give independent
rows of $H_h^0$. To see this, suppose there is a nonzero linear
relation among their rows and choose an inclusion-maximal
$D\subseteq S$ with nonzero coefficient. Evaluate the relation
on all columns
\[
 x_{S\setminus D}v,\qquad v\ \text{a product of length at most }j+1 .
\]
These columns fit because $h\ge2(j+1)$. For the $D$ term the
product is $x_Sv$. Every other term with nonzero coefficient misses
a member of $D$ before multiplication by $v$, hence is a proper
divisor of $x_S$ times $v$. This contradicts the choice of the
row. Since $2^{j+1}>s$, the spanning assertion follows. Use
symmetry to restrict also to the short columns. The rank is
unchanged in both restrictions.
\end{proof}

\begin{proposition}[Atomic representation on original labels]
\label{prop:orig}
Under the hypotheses of Lemma~\ref{lem:flat}, $\lambda$ on $F_{2h}^0$
is a sum of $k=\rk H_h^0$ evaluations at distinct partial assignments,
with nonzero weights in $K$. The representation by at most $s$ such
evaluations is unique after merging repetitions and dropping zero
weights.
\end{proposition}
\begin{proof}
On $F_{j+1}^0$ use the symmetric bilinear form $(f,g)=\lambda(fg)$.
Quotient by its radical to obtain a nondegenerate space $V$ spanned
by classes of $F_j^0$, by Lemma~\ref{lem:flat}. For every indicator
$x_i$ define
\[
 P_i[f]=[x_i f]\qquad (f\in F_j^0).
\]
If $[f]=0$, then $\lambda(x_i f g)=\lambda(f x_i g)=0$ for all
$g\in F_j^0$, and these classes span $V$. This verifies
well-definedness. The $P_i$ are self-adjoint and satisfy
\[
 (P_iP_l[f],[g])=\lambda(x_l f x_i g),\qquad f,g\in F_j^0 .
\]
The multiplication table implies commutativity, idempotence, and
$P_iP_l=0$ on incompatible pairs. Repeatedly split $V$ into the
kernel and image of each commuting idempotent. This gives simultaneous
eigenspaces over $K$ with Boolean eigenvalues. The eigenvalue patterns
are partial assignments because incompatible labels cannot both
have eigenvalue one.

The class $[1]$ is cyclic. Products of length at most $j+1$ in the
operators applied to $[1]$ give precisely the corresponding monomial
classes. On a common eigenspace every product acts by a scalar, so
each nonzero eigenspace is a line and receives a nonzero component
of $[1]$. Distinct eigenspaces are orthogonal by self-adjointness.
The form on each line is nondegenerate, so the self-pairing of
its component is a nonzero weight, also in characteristic two.
Let $\lambda_0$ be the corresponding weighted sum of evaluations.
Splitting any word of length at most $2j+2$ into two halves and
pairing the classes proves agreement with $\lambda$ up to this
length.

The remaining degrees require care. Equality on a small principal
submatrix alone does not give a flat extension to arbitrary supplied
moments. Set $\xi=\lambda-\lambda_0$. Its moment matrix at order
$h$ has rank at most $2s$. If $\xi\ne0$, take a shortest product
$x_S$ with nonzero value. It has $D=|S|\ge 2j+3$ and no repetitions.
For every $\lfloor D/2\rfloor$-subset $A\subset S$ take row $x_A$
and the corresponding column $x_{S\setminus A}$. Off the diagonal
the union is smaller than $S$. The resulting submatrix is therefore
$\xi(x_S)$ times an identity matrix of size
\[
 \binom{D}{\lfloor D/2\rfloor}
 \ge \binom{2j+3}{j+1}>2s .
\]
For $j=0$ the last comparison is $3>2$. For $j\ge1$ the binomial
coefficient starts at ten for $j=1$ and more than doubles at each
step, so is at least $2^{j+2}$. This proves equality on the full
domain. The number of terms is the rank of $H_{j+1}^0$, and hence
also that of $H_h^0$ by the representation and inclusion. To prove
uniqueness, subtract two representations and apply
Lemma~\ref{lem:bits} to at most $2s$ patterns. The required degrees
are at most $j+1$.
\end{proof}

\subsection{Passing through both cost constraints}
The entry functions of the full matrix may involve original degrees
larger than $2h$. We next prove that their values are already forced.
This argument is why the cost budget on a side counts attached
labels instead of counting every label in the expanded product.

\begin{theorem}[Classification of small ranks]\label{thm:atoms}
For $W$ as constructed in Section~\ref{sec:selector}, every matrix
of rank $k\le s$ has a unique expression
\[
 H=\sum_{i=1}^{k} c_i v_{\omega_i}v_{\omega_i}^{\mathsf T}
\]
up to ordering, with distinct valid tuples $\omega_i$ and nonzero
$c_i\in K$. Conversely every such sum has rank exactly $k$.
\end{theorem}
\begin{proof}
Let $H=H_\lambda$. On original labels alone apply
Proposition~\ref{prop:orig} to obtain at most $s$ atoms.
Evaluate their weighted sum $\lambda_0$ on all of $\mathcal F$,
whether or not its tuples are valid. Its matrix is a sum of at most
$s$ squares with scalar coefficients. The residual $\xi=\lambda-\lambda_0$
has matrix of rank at most $2s$ and vanishes on $F_{2h}^0$.

If the residual is nonzero, take a shortest splittable list with
nonzero residual. Among such lists minimize the number of cost-zero
$g_P$ factors. There are none. Expanding one would give a nonzero
term either shorter or of the same length with fewer such factors,
and the new list would remain splittable. Idempotence also excludes
repeated generators. Let $p$ count the factors of positive cost and
$q$ count the original labels. We have
\[
 p\le 2j,\qquad p+q\le 2h,\qquad p+q+2j>2h .
\]
Indeed expanding the positive-cost factors gives original degree
at most $p+q+2j$. Thus $q>2h-4j$. Fix a split of the list, retaining
the $p_1$ and $p_2$ positive-cost factors on their respective sides.
Use as rows the fixed row factors times each $(h-p_1)$-subset of
the $q$ original labels. As columns use the fixed column factors
times the corresponding complements. The column lengths are
$p_2+q-h+p_1\le h$, with both costs unchanged. For an off-diagonal
pair a repeated original label shortens the product after idempotent
reduction, still within budget. We have a nonzero scalar diagonal
matrix of size
\[
 \binom{q}{h-p_1}\ \ge\ \binom{2j+4}{j+2}\ \ge\ 2^{j+2}>2s ,
\]
since $h-p_1$ and $q-h+p_1$ are both at least $j+2$.
The middle lower bound follows by choosing one member of each of
$j+2$ disjoint pairs. This contradiction extends the representation
to the full domain.

If an atom is invalid, choose one part missed by it in each copy.
Use Lemma~\ref{lem:bits} to interpolate its indicator on the support
by a polynomial of degree at most $j$ in original labels. Multiply
this polynomial by the product of the $d$ chosen missing-part
indicators. Every term lies in $\mathcal D$. Indeed distribute
its labels among copies, discarding incompatible terms and removing
repetitions. The sum of the attached costs is at most $j$, so
every partition into two groups of $h$ copies is admissible.
Evaluation gives precisely the nonzero weight of the chosen atom,
contrary to the definition of $W$.

Finally the columns $v_{\omega_i}$ are independent by interpolation
on original labels. If $V$ is their matrix, a left inverse of $V$
and its transpose recover the invertible diagonal of weights from
the sum. Hence the rank is exactly the support cardinality.
Uniqueness follows already on original labels.
\end{proof}

\subsection{Size, arithmetic and hardness}
Each admissible side can be described by $O(h+j)$ labels, part
names and delimiters. The $d$ copy indices cost no more than a
constant multiple of $\log(m+1)$ bits each after padding. A product
of two sides expands to original degree at most $2h+2j$, with at
most $5^{2h}$ signed terms before collection, because a part has at
most four labels. All clique indices needed can be enumerated in
$m^{O(\log(s+1))}$ time. One may enumerate the splits themselves
to generate \eqref{eq:gaptest}, avoiding a separate optimization
problem. The evaluation functions on exponentially many assignments
are never listed. Only their coefficients in the clique basis are
used.

Compute a basis of $\mathcal F$ adapted to $\mathcal D$ by elimination.
The dual quotient basis gives the matrices spanning $W$. Over $\QQ$
determinant bounds on these linear systems give polynomial bit length
in the matrix dimensions and initial bit lengths, which here are
$O(h+1)$ before elimination. For conditioning, from each basis
matrix subtract its orthogonal projection onto the span of the
\emph{original} preceding matrices in the Frobenius inner product.
Each projection uses one Gram system of that span. This construction
uses a bounded number of successive stages of rational linear
algebra. Scale by powers of two so the resulting orthogonal matrices
have norms between one and two, and finally clear denominators by
one common positive multiple. The multiple has bit length at most
the sum of the denominator bit lengths. Over a fixed finite field
use elimination directly and omit the conditioning. The computed
bases remain bases under extension of the field.

\begin{proof}[Proof of the rank assertions of Theorem~\ref{thm:gap}]
If $G$ is colorable, Proposition~\ref{prop:gapspan} gives the
specified basis. If it is not, no tuple is valid and
Theorem~\ref{thm:atoms} excludes all nonzero matrices of rank at
most $s$, even after extension to an algebraic closure. Apply
Lemma~\ref{lem:contraction}. In a grouped power the product basis
remains independent. A nonzero matrix in $W^{\otimes a}$ has a
nonzero submatrix in $W$ obtained by fixing all row and column
indices outside one position, so the minimum remains at least
$s+1$ on negative instances. Positive decompositions tensor
directly. The complex equations vanish also on real Euclidean
limits, and rational decompositions give the real upper bounds.
\end{proof}

\begin{corollary}\label{cor:gapgrowth}
Approximating any of the indicated tensor ranks within any fixed
additive error is NP-hard. The minimum nonzero matrix rank in the
slice space is hard to approximate within any fixed multiplicative
factor. Moreover for each fixed $0<\alpha<1$, a deterministic
polynomial-time estimate of the tensor ranks within additive error
$2^{(\log_2 L)^\alpha}$ on explicit inputs of bit length $L$
would imply $\mathrm{NP}\subseteq\mathrm{QP}$, where $\mathrm{QP}$
denotes deterministic quasipolynomial time.
\end{corollary}
\begin{proof}
Choose $s$ greater than twice the additive error, or with $s+1$
larger than the square of the proposed two-sided factor for the
matrix problem. The two approximation intervals are disjoint.
For the growing bound choose a positive integer $\beta$ with
$\alpha(1+\beta)<\beta$. Set $s=2^{\lceil\log_2m\rceil^\beta}$.
For large $m$ no padding is necessary and the construction gives
$\log_2 L=O((\log m)^{1+\beta})$. Twice the proposed error is
less than $s$ for all sufficiently large $m$. Comparing with
$r+s/2$ decides three-colorability in quasipolynomial time.
The finitely many smaller cases can be decided by enumeration.
\end{proof}

\section{The geometry of the low-rank strata}\label{sec:gapstrata}
The reduction used only the two extreme conclusions of
Theorem~\ref{thm:atoms}. In fact the same matrix space has a
particularly simple geometry up to rank $s$. We analyze it
scheme-theoretically on each exact-rank stratum. The relevant
scheme structure here is defined by minors of a matrix in $W$.
It is distinct from the ambient border-rank ideals in
Section~\ref{sec:detect}.

Let $\mathcal A$ denote the finite set of valid tuples and
$B_\omega=v_\omega v_\omega^{\mathsf T}$. For $S\subseteq\mathcal A$
let $L_S$ be the span of the $B_\omega$ with $\omega\in S$. In this
section take $K$ algebraically closed unless otherwise stated. For
$1\le b\le s$ let $D_b(W)$ be the affine scheme on $W$ given by the
$(b+1)$-minors.

\begin{theorem}\label{thm:strata}
The reduced support of $D_b(W)$ is the union of $L_S$ over
$|S|\le b$. Each such space has dimension $|S|$ and
$L_S\cap L_{S'}=L_{S\cap S'}$ whenever $|S|,|S'|\le b$.
The locus of matrices of rank exactly $b$ in $D_b(W)$ is a
disjoint union of smooth copies of $(K^\times)^b$, one for each
$b$-element subset of $\mathcal A$, with their ordinary reduced
scheme structures. In particular the projective rank-one section
of $W$ consists of exactly the reduced valid points.
\end{theorem}

Set-theoretically the theorem follows from the classification and
interpolation. A tangent direction at a diagonal sum, however,
might a priori move the support infinitesimally. The next proof
rules this out. It also explains why signs of weights play no role.

\begin{lemma}\label{lem:tangentmoment}
Suppose $M=\sum_{\omega\in S} c_\omega B_\omega$ with $|S|=b\le s$
and all $c_\omega\ne0$. If $M+\varepsilon M'$ belongs to
$D_b(W)$ over $E=K[\varepsilon]/(\varepsilon^2)$, then
$M'\in L_S$.
\end{lemma}
\begin{proof}
Choose $b$ original monomials of degree at most $j$ whose evaluations
on $S$ form an invertible matrix, using Lemma~\ref{lem:bits}.
For the set $S$ of size one the constant suffices. The corresponding
principal submatrix of $M$ is invertible, since its determinant is
the square of the evaluation determinant times the product of the
weights. The same minor is a unit over $E$.

Write $\Lambda$ for the moment functional corresponding to the
deformation. On the original monomials up to length $j+1$, use the
pairing $\Lambda(fg)$. Its matrix has a unit principal block of
size $b$. Its Schur complement vanishes because its entries times
the determinant of that block are $(b+1)$-minors. The quotient by
the radical is therefore free over $E$ with the chosen basis, and
the induced form is perfect. In particular degree at most $j$
already spans. The multiplication operators of
Proposition~\ref{prop:orig} are well defined by its same pairing
identity over $E$. They are commuting self-adjoint idempotents.

Each projector onto a joint pattern can be written as a product
of the $P_i$ and $1-P_i$. Projectors that vanish on reduction
have zero image by Nakayama's lemma. Those for patterns in $S$
have image free of rank one since they split off projective
summands over a local ring. The pairing on these lines and the
cyclic vector thus give weights
$c_\omega+\varepsilon c'_\omega$ supported on the very same
patterns. The operator computation proves agreement through degree
$2j+2$ on original labels.

To pass to the full supplied matrix we need a bound over $K$.
The same unit principal block works on all indices. Change basis
over $K$ to put the constant matrix in block form with just a
nonsingular upper $b$-square block. The tangent matrix has zero
bottom-right block by the Schur complement identity. Subtracting
$\sum c'_\omega B_\omega$ preserves this property, since each
$v_\omega$ is in the column space of $M$. The difference has
rank at most $2b$ by splitting it into its first $b$ rows and the
remaining rows supported in $b$ columns. Its functional vanishes
through original degree $2j+2$. The shortest-product diagonal
minor in Proposition~\ref{prop:orig} forces vanishing through
degree $2h$ on original labels. The two-budget diagonal minor
in Theorem~\ref{thm:atoms} forces vanishing on the rest of
$\mathcal F$. Hence $M'=\sum c'_\omega B_\omega$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:strata}]
The matrices indexed by any at most $2s$ patterns are independent
by interpolating the labels in the column indexed by the empty
list. The required degree is at most $j+1\le h$. This gives the
intersection formula. Theorem~\ref{thm:atoms} describes the union
on closed points, hence its reduced structure. Each rank-$b$ point
lies on exactly one of the $b$-dimensional spaces. These spaces
are contained scheme-theoretically in $D_b(W)$ by the rank-one
expressions. At such a point the tangent space has dimension $b$
by Lemma~\ref{lem:tangentmoment} and the opposite inclusion from
the linear space. Its local ring is regular of dimension $b$.
Removing the smaller spans leaves one torus in each component.
Projectivizing the case $b=1$ proves the last assertion.
\end{proof}

\begin{corollary}[Counting low-rank matrices]\label{cor:countatoms}
Let $A$ be the number of valid tuples. Over a finite field
$\mathbb F_q$ the number of matrices of rank exactly $b\le s$ in
$W$ is
\[
 \binom Ab(q-1)^b .
\]
For $b\ge1$ the projective count is $\binom Ab(q-1)^{b-1}$.
Writing $p=|\Omega|$ and $f$ for the number of full assignments
in one copy, we have $A=p^d-(p-f)^d$.
\end{corollary}
\begin{proof}
The representation was proved over the ground field. Choose the
support and then its nonzero coefficients. Scalar multiplication
acts freely on nonzero matrices. The complement of the valid set
is the product of the sets of nonfull assignments.
\end{proof}

If $A\ge b+1$, every matrix of rank less than $b$ on the reduced
support is singular there. Indeed its support extends to at least
two distinct $b$-element supports. The tangent space contains both
linear spaces, and their span has dimension greater than $b$.
For the determinantal scheme itself all differentials of the
$(b+1)$-minors vanish below rank $b$. These observations explain
why the assertion of reducedness in Theorem~\ref{thm:strata}
was localized to the top stratum. The case of a negative instance
is especially instructive. The only affine point is zero, yet the
minors have degree at least two, so the origin has the full tangent
space $W$ when $b\ge1$.

\subsection{Products with an arbitrary matrix space}
A single contraction often loses substantial information. Here
one can control all the contractions at once and obtain an exact
formula for the rank of a small matrix in a product space.

\begin{theorem}\label{thm:sparseproduct}
Let $U\subseteq K^{a\times b}$ be any matrix space and let
$X\in W\otimes U$ in grouped matrix coordinates have rank
$k\le s$. There is a unique set $S$ of at most $k$ valid tuples
and a unique family of nonzero $Y_\omega\in U$ for $\omega\in S$
such that
\[
 X=\sum_{\omega\in S}B_\omega\otimes Y_\omega,\qquad
 k=\sum_{\omega\in S}\rk Y_\omega .
\]
The assertion holds over any field. In the case $X=0$ we take
$S=\varnothing$.
\end{theorem}
\begin{proof}
Pass first to an algebraic closure. Contract the last two matrix
indices by vectors $u,v$, respectively. The resulting element
$X(u,v)$ of $W$ has rank at most $k$, by left and right matrix
multiplication. The irreducible affine space of pairs $(u,v)$
is covered by the closed inverse images of the finitely many
spaces $L_S$, $|S|\le k$, under this bilinear map. One inverse
image is the whole space. Evaluating on coordinate vectors shows
that every coefficient matrix in the first pair of indices belongs
to this same $L_S$. Thus $X\in L_S\otimes U$. Linear independence
allows coefficient extraction by dual linear forms on $W$.
Discard zero coefficients. All the basis matrices are defined over
the ground field, so these forms may be chosen there too.

The vectors $v_\omega$ for $\omega\in S$ are independent. Complete
them to a basis and change row and column coordinates so that
$B_\omega$ becomes a diagonal matrix unit. The grouped matrix is
then block diagonal with blocks $Y_\omega$ and a zero part.
This proves the sum formula. Comparing any two expressions uses
at most $2k$ basis matrices, which are independent by the preceding
interpolation argument. This proves uniqueness.
\end{proof}

\begin{corollary}\label{cor:poweratoms}
Every matrix in $W^{\otimes a}$ of rank $k\le s$ is a sum of
exactly $k$ nonzero terms on distinct ordered $a$-tuples of valid
atoms, each term a scalar times the product of the corresponding
squares. This expansion is unique up to order. Over $\mathbb F_q$
the count is $\binom{A^a}k(q-1)^k$.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{thm:sparseproduct} and induct on $a$. Every
remaining block has rank at most $s$, and the ranks add. Conversely
for a proposed expansion group by the first atom. Independence
there gives a block decomposition and induction counts the rank.
Counting supports and weights finishes the proof.
\end{proof}

The product theorem is useful even outside the coloring problem.
Its proof works whenever all matrices up to rank $s$ in a space lie
in the union of finitely many spans of at most $s$ specified outer
products whose left and right lists are separately independent on
each such span. For uniqueness one also needs independence of the
outer products across a union of two supports. Finiteness is used
in passing from a separate support for each contraction to one
support for the entire family. A continuously varying rank-one
section need not have that property.

\section{Uniform separation and recovery}\label{sec:robust}
The lower bound on border cactus rank is a closed-set exclusion.
To obtain a relative distance bound uniform in the graph size,
we prove a local alternative for determinants of the moment
matrix. The constants can be computed for each $s$ by elimination
over the reals. This use of elimination concerns finite patterns
whose sizes depend on $s$ alone.

\subsection{Restriction to an induced graph}
Fix $s$ and hence $j,h,d$. The same construction of functions and
matrices makes sense on a graph of any size, including fewer than
$j+2$ vertices. We do not need $r>0$ for a restriction. For a
subset of the vertices retain their ordinary parts in both lists
and all selector parts in all copies. A partial assignment of the
induced problem extends to the full problem by leaving the omitted
vertices unassigned. Restriction of assignments is thus surjective,
and pulling back their functions is injective. The new row lists
are among the old ones, and every new test is an old test.
Consequently the principal submatrix on retained lists is a
moment matrix for the induced problem. A valid tuple on the full
problem remains valid on the induced problem.

A bounded witness will mean one of two failures of a proposed
Boolean tuple of label values. Two incompatible labels may both
be present, or there may be one completely missing part in every
copy. If neither failure occurs the tuple is valid. Each failure
uses at most $L_0=2+d$ graph vertices in addition to the ever-present
selectors. The first condition includes the rule that two labels
in the same part are incompatible.

\begin{lemma}[A local alternative]\label{lem:localminor}
Fix $B\ge1$, $1\le k\le s$ and a rational $\tau>0$. There is a
computable rational $\delta\in(0,1)$, depending only on
$B,k,s,\tau$, with the following property. Suppose a complex
moment matrix has entries of modulus at most one. Suppose its
restriction to a core of at most $B$ vertices has a $k$-minor of
modulus at least $\tau$. Then either
\begin{enumerate}
\item some restriction extending the core by at most $L_0$ vertices
has a $(k+1)$-minor of modulus at least $\delta$, or
\item a product $p$ of at most $j$ original literals on the core
satisfies $|\lambda(p)|\ge\delta$, and rounding
$\lambda(px_i)/\lambda(p)$ to the nearer of zero and one for all
labels gives a valid tuple. Each ratio lies within $1/4$ of its
rounded value.
\end{enumerate}
The empty product is allowed.
\end{lemma}
\begin{proof}
We prove a finite, slightly stronger assertion. For each labelled
core and each admissible core matrix with the specified minor, call
an extension admissible at tolerance $\delta$ if it is a moment
matrix of a labelled induced extension by at most $L_0$ vertices,
agrees with the core, has entries bounded by one in modulus, and
has every $(k+1)$-minor of modulus less than $\delta$. Include
the extension by zero vertices. We claim there is one $p$ with
the asserted denominator bound whose ratios on \emph{every}
admissible extension are within $1/4$ of bits making that extension
valid. This is required only when the core itself satisfies the
minor upper bounds. In the absence of the first alternative, the
claim implies the lemma by applying it to every possible failure
witness in the original graph. The ratios for labels in a common
restriction are consistent because they use only the core and that
label.

Suppose the finite assertion fails for tolerances decreasing to
zero. Pass to a subsequence with fixed labelled core and a fixed
large $k$-minor, then take an entrywise limit of the core matrices.
All linear moment conditions persist. The limit has rank exactly
$k$. By Theorem~\ref{thm:atoms} it is a weighted sum of $k$ distinct
valid atoms. Choose one of them isolated on this support by a
literal product $p$ from Lemma~\ref{lem:bits}. Its limiting
denominator is the nonzero weight $c$ of that atom. For small
tolerances the denominator bound holds, so there must be a bad
admissible extension for this particular $p$.

Again fix its labelled graph by a subsequence and pass to a limit.
The extended matrix has rank at most $k$ by the small minors and
at least $k$ by restriction. Its $k$ valid atoms restrict to exactly
the $k$ original atoms with their weights unchanged. Indeed any
coalescence or cancellation would drop the rank of the restriction,
and uniqueness then identifies its representation. The limiting
ratios for all labels in the extension are exactly the bits of
the unique extension of the chosen atom. Since the extension is
finite, all the ratios eventually lie within $1/4$ of this valid
pattern. This contradicts the choice of the extension. Evaluation
of each moment used here is continuous in the entries, since it is
a fixed linear combination of entries on a fixed labelled graph.

To compute a tolerance, enumerate $\delta=2^{-l}$ for $l\ge1$ and
test the finite assertion for each. There are only finitely many
core and extension graphs of the indicated sizes and finitely many
choices of $p$ and of bit patterns. Represent complex numbers by
real and imaginary parts. Linear consistency equations for moments
are obtained by clique expansion. Absolute value comparisons use
squared moduli, and ratio comparisons can be multiplied by the
nonzero squared denominator. The assertion is therefore decidable
by real quantifier elimination \cite{gapBPR}. The contradiction
argument gives termination. The procedure has no claimed practical
running time in $s$.
\end{proof}

\begin{theorem}[Recovery from small minors]\label{thm:decoder}
There is a computable rational $\gamma_s>0$ such that every matrix
$H_\lambda\in W$ with maximum entry modulus one either has an
$(s+1)$-minor of modulus at least $\gamma_s$ or yields a coloring
by the rounding in Lemma~\ref{lem:localminor}. On exact rational
real and imaginary input the coloring can be found deterministically
in polynomial time for fixed $s$ in the second case.
\end{theorem}
\begin{proof}
A unit-modulus entry involves at most $B_1=2h+2j$ original vertices,
counting a part name and every attached label. Its restriction gives
a $1$-minor with $\tau_1=1$. Apply the local alternative successively
with
\[
 B_{k+1}=B_k+L_0,\qquad
 \tau_{k+1}=\delta(B_k,k,s,\tau_k).
\]
If rounding never succeeds we find an $(s+1)$-minor of modulus
at least $\gamma_s=\tau_{s+1}$. Otherwise a full copy recovers
a coloring from its selected list. For the algorithm it suffices
to enumerate all literal products of length at most $j$ in all the
labels, ignoring zero denominators, and check the rounded answers.
The moments are obtained by expanding literals into original
monomials of length at most $j+1$. Comparing squared distances to
zero and one requires only rational arithmetic. This search uses no
numerical approximation to $\gamma_s$.
\end{proof}

\begin{corollary}[Distance bound]\label{cor:robust}
The relative distance assertion of Theorem~\ref{thm:gap} holds with
\[
 \epsilon_s=\min\left\{\frac12,\,
 \frac{\gamma_s}{(s+1)!\,(s+1)\,2^s}\right\}.
\]
\end{corollary}
\begin{proof}
On a negative instance the normalized moment matrix has the large
minor. A perturbation of maximum entry modulus $\eta\le1$ changes
a determinant of size $s+1$ by at most
$(s+1)!(s+1)2^s\eta$, by telescoping each product in the determinant
expansion. Thus the max-entry distance to matrices of rank at most
$s$ is at least $\epsilon_s$.

Undo the common denominator multiplier on the tensor. Its orthogonal
slices now have Frobenius norms in $[1,2]$. Any complex unit vector of
third-mode coefficients gives a contraction of Frobenius norm at least
one and maximum entry modulus at least $1/N$. Hence its Frobenius
distance to rank at most $s$ is at least $\epsilon_s/N$.
By Lemma~\ref{lem:contraction} a tensor in the border cactus locus
at threshold $r+s-1$ has some unit contraction of rank at most $s$.
Apply this contraction to the difference. Contraction does not
increase the Frobenius norm, and the tensor before perturbation
has norm at most $2\sqrt r$. Common scaling preserves the ratio.
\end{proof}

The same proof gives a useful recovery statement. If a proposed
approximation of relative error strictly below the displayed bound
comes with a unit contraction to a matrix of rank at most $s$, the
corresponding normalized contraction of the input cannot have the
large minor. The decoder therefore applies to this input contraction.
For an explicit sum of at most $r+s-1$ simple tensors one may
annihilate $r-1$ third vectors, or all of them when fewer are
supplied. For rational data the contracting vector can be taken
rational before normalization. The ratios used in rounding are
scale invariant. This conclusion requires the approximating data,
whereas the distance lower bound itself is an assertion about the
whole closed locus.

\section{What the thresholds measure}
Three distinctions are useful in comparing these constructions.
First, Theorem~\ref{thm:degrees} counts equations of large degree
in an ambient description. Theorem~\ref{thm:circuits} uses auxiliary
coordinates. Eliminating those coordinates can recover high
degree even when the relations before elimination are quadratic.
The curvilinear example in Section~\ref{sec:profiles} gives an
explicit instance of that change.

Second, a failure of rational descent can persist at every finite
power while the asymptotic rank equals the flattening bound.
Corollary~\ref{rrallcosts} gives a constant multiplicative cost
for descent of decompositions over a fixed finite extension. In
contrast, the negative instances of Theorem~\ref{thm:gap} have an
obstruction over the algebraic closure itself. There the power
bound is additive and does not by itself imply any strict
asymptotic inequality.

Finally, the parameter $s$ in the gap construction is fixed
before the polynomial-time bound is taken. Increasing $s$
enlarges the moment space. The uniform distance proof gives a
computable constant for each $s$, with no efficient dependence
on $s$ asserted. Obtaining a growing gap at polynomial cost in
the graph size, or an effective estimate on that constant
suitable for numerical reconstruction, would require additional
control of these two steps.

\end{document}